\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Deterministic volume approximation with a square-root exponent}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Given $m$ rational inequalities bounding a full-dimensional polytope
in dimension $d$, we deterministically approximate its volume to
relative error $\varepsilon$. The bit cost is polynomial in input length
times $\exp(O(\sqrt d\,\log^C(4md/\varepsilon)))$ for an absolute $C$.
For polynomially many rows and inverse polynomial tolerance the
overhead beyond polynomial input cost is subexponential in $d$.
We resolve nearby
walls in independent directions and integrate a smooth density
by testing polynomial changes of variables. Contraction of Gaussian
transport in directions of high curvature controls the degree.
The same exponent suffices for additive error in log Gaussian probabilities on
full-dimensional rational polyhedra, even unbounded ones.

\end{abstract}

\section{How many directions must be resolved?}

A uniform point of the unit cube sees on average $d\beta$ upper
faces within distance $\beta\in(0,1)$. Listing each row twice
doubles the count. We can discard copies. What if the walls are
almost parallel and each cuts off a different piece?

\begin{statementblock}{Theorem}{main}{Deterministic relative volume}

Let \(P\subset\mathbb R^d\) be bounded and full dimensional, given by \(m\) rational linear inequalities, with \(d\ge1\). Repetitions and redundant rows are allowed. For rational \(0<\varepsilon\le1/2\), put \(b=\lceil \log_2(4md/\varepsilon)\rceil\) and let \(L\) be the binary input length. For some absolute constant \(C\) a deterministic algorithm returns a positive dyadic number in \([(1-\varepsilon)|P|,(1+\varepsilon)|P|]\) in

\[              \operatorname{poly}(L)\exp O(\sqrt d\, b^C)\]

bit operations. In particular the dimension overhead is subexponential for polynomially many rows and inverse polynomial tolerance.

\prooflink{main}{Completion}\end{statementblock}

\subsection{What changes when the inequalities are known?}

Random sampling gives polynomial time~\cite{dfk}. For deterministic
oracle access, Dadush~\cite[Theorem~2.2]{dadush} gives a factor
$(1+\delta)^d$ in time $2^{O(d)}(1+1/\delta)^d$.
Taking $\delta=\varepsilon/(2d)$ gives relative accuracy at
exponential cost. With explicit inequalities, the earlier
least-squares algorithm~\cite{fit} gives a polynomial-time estimate
on the scale of the $d$th root. A factor of two there still
allows a factor of $2^d$ in volume.

We use the rows both to choose directions and to write down the
remaining integral. For very long lists our bound can still exceed
exponential in $d$.

\subsection{What a second wall costs}

Fix the horizontal coordinate. For a unit normal $a$, a vertical
step of length $t$ changes the slack $b-a^\top x$ by $t|a_2|$ in
absolute value. Which wall can we reach if each has slack $t/2$?

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \foreach \x/\dx/\dy/\walltype/\slacksize in
    {0/1/0/Repeated/0,3.9/0.96/0.28/Tilted/0.28t,7.8/0/1/Perpendicular/t}{
    \begin{scope}[shift={(\x,0)}]
      \node at (0,1.97) {\small\walltype};
      \draw[secondaryink,->] (-1.18,0) -- (1.55,0);
      \draw[secondaryink,densely dotted] (-.6,-.2) -- (-.6,1.6);
      \fill (-.6,0) circle (1.6pt);
      \ifdim\dy pt>0pt
        \draw[very thick,accent,dashed] ({-.6+1.66*\dx},0)
          -- ({-.6+1.66*\dx},{1.66*\dy});
      \fi
      \draw[very thick,->] (-.6,0) -- ({-.6+1.66*\dx},{1.66*\dy});
      \node at (0,-.49) {$\slacksize$};
    \end{scope}
  }
\end{tikzpicture}

{\small Each arrow in bold is a unit normal. Below it is the
largest change of slack in a free step of length $t$.}
\end{center}

Only the perpendicular wall is reachable. In general, project
the normal onto the free subspace. Its projected length sets
the width of the transition from inside to outside.

\subsection{How much should we smooth?}

Replace a sharp cut by a smooth weight between zero and one.
Inside the cut, restore the missing weight as a second term.
Choosing this correction adds the normal to the resolved span.
A second copy of the row then needs only an exact test.
Far inside, corrections carry little weight. Outside, the smooth
term leaks a little mass. Section~\ref{sec:2} bounds both the leakage and
the loss from dropping branches with too many corrections.

Write the width scale as $\beta=d^{-a}$. A wide transition creates
more corrections. A narrow one requires higher degree polynomials
in the Gaussian coordinates of a change of variables. Here are
three choices in our bound, suppressing logarithmic factors.
\[
\begin{array}{lccc}
  & a=1/3 & a=1/2 & a=2/3\\
 \text{Width-dependent boundary cost }d\beta &d^{2/3}&\sqrt d&d^{1/3}\\
 \text{Degree }1/\beta &d^{1/3}&\sqrt d&d^{2/3}
\end{array}
\]
The boundary estimate also has a width-independent $\sqrt d$
term on this scale. At $a=1/2$ all three costs fit that bound.

\subsection{Why curvature helps}

Why does a steep transition still admit this degree?
Consider a one-dimensional target proportional to $\exp(-y^2/(2\beta))$.
Its negative log density has curvature $1/\beta$, but the map
from a standard Gaussian is $y=\sqrt\beta\,x$. Its derivative
appears twice when we evaluate the curvature on two displacements.
\[
   \underbrace{\sqrt\beta}_{\text{one displacement}}\,
   \underbrace{\beta^{-1}}_{\text{curvature}}\,
   \underbrace{\sqrt\beta}_{\text{another displacement}}=1 .
\]
This calculation is exact for a Gaussian. Our target has curvature
whose size and directions vary with position. The hard step is
keeping both displacements paired with it as we differentiate.

\subsection{An application to rare Gaussian events}

Move a halfspace far into a Gaussian tail. An additive probability
estimate can now report zero. Corollary~\ref{thm:gaussian} estimates
the logarithm to additive accuracy. A quadratic program~\cite{ktk}
locates the highest density available inside the region. Measuring
energy from there lets us work with bounded sets even when the
region is unbounded.

\subsection{What the proof uses}
The algorithm solves rational linear and semidefinite programs
\cite{gls,dkv}. How can it optimize without knowing the exact
transport? The polynomial tests must reject values that are too
optimistic. To show they admit a good value, it suffices to prove
that a short polynomial approximation exists. This is where we
use the Hessian metric of the transport~\cite{kol,kk}. The geometric
and analytic estimates use a dimension-free Poincar\'e inequality
and an entropy jump~\cite{bk,bkl,bn}.

\section{Where the square root comes from}\label{sec:1}

Why does a factor of \(\sqrt W\) per derivative lead to degree near \(W\)? Here \(W\) bounds slopes and is of order \(\beta^{-1}\) up to logarithms in the application. Expand a function in Gaussian orthogonal polynomials (Hermite polynomials). Differentiating a normalized term of degree \(j\) multiplies its norm by \(\sqrt j\), counting all partial derivatives together. After \(l\) derivatives we can therefore read the tail estimate backwards.

\[ \|\text{terms above degree }k\|_2
 \le \frac{\|D^l f\|_2}{\sqrt{k(k-1)\cdots(k-l+1)}}\qquad(k\ge l).\]

When \(k\ge 2l\), each derivative in the denominator buys at least \(\sqrt{k/2}\). Section \ref{sec:9} bounds the numerator for the required functions by a polynomial prefactor times \((\sqrt W\,\log^{O(1)}N)^l\), where \(N\) bounds the local data and inverse accuracy. Taking \(l\) logarithmic lets the gain absorb that prefactor. The degree needs only a logarithmic factor beyond \(W\).

\textbf{How the pieces fit.} Start with the volume calculation or with the estimate that makes it fast. They meet at Lemma \ref{thm:smooth}.

\begin{itemize}
\tightlist
\item
  \textbf{What the algorithm does.} Sections \ref{sec:2} through \ref{sec:3} split the volume into integrals with controlled slopes and finish the cost calculation assuming Lemma \ref{thm:smooth}. Sections \ref{sec:4} through \ref{sec:5} turn that lemma into one semidefinite program per smooth integral.
\item
  \textbf{Why the program works.} A short polynomial approximation to an exact change of variables witnesses a good value. Sections \ref{sec:6} through \ref{sec:8} control its derivatives. Section \ref{sec:9} gives the Hermite tails needed for the witness and the tests against it. The algorithm is never given the exact map.
\end{itemize}

Equation numbers are local to the numbered sections. Constants may depend on fixed exponents in polynomial bounds.

We use rational linear programming and well-bounded convex optimization. For the geometric estimates we use the Poincare constant 25 for isotropic log-concave laws from \href{https://arxiv.org/pdf/2610.07728v3\#page=3}{Balasubramanian and Kasiviswanathan, Theorem 1.1} and the entropy jump in \href{https://arxiv.org/pdf/1206.5098v4\#page=3}{Ball and Nguyen, Thm. 1}. The transport estimates only require an absolute Poincare constant.

\section{Exposing independent directions}\label{sec:2}

\subsection{Getting the body into position}\label{getting-the-body-into-position}

We use natural logs unless a base is shown. No rounding data are needed as input. For rows \(u_i^\top x\le b_i\) maximize \(r\) subject to

\[             u_i^\top x_0+r\|u_i\|_1\le b_i,\quad r\ge0 .\]

The optimal cube has positive radius, so it contains the Euclidean ball of radius \(r\) centered at \(x_0\). Maximize both signs of each coordinate of \(x-x_0\) over the polytope. The sum of the larger bounds for the individual coordinates is a concentric outer radius. Rational linear programming gives these data with polynomial bit cost. Discard zero normals.

For a body containing the unit ball write its inequalities as \(a_i^\top x\le1\), its slacks as \(s_i(x)=1-a_i^\top x\) and \(X\) for a uniform point. We first reduce to bodies satisfying

\[ B_2^n\subseteq P\subseteq D B_2^n,\quad D\le60n,\qquad
 \mathbb E XX^\top\preceq1024 I,\qquad
 \min_i\mathbb E s_i(X)\ge1/8.                              \tag{1}\]

We may increase dimension by two and replace \(m\) by \(m+O(n)\). Only polynomially many calls with inverse error polynomial in \(n,1/\varepsilon\) will be used. All expectations in the proof specify calculations or estimates. The algorithm draws no random samples.

\subsection{Moving the coordinates}\label{moving-the-coordinates}

A nonnegative random variable with log-concave density has standard deviation at most its mean. Its survival function \(F\) is log-concave by log-concavity of marginals. Hence \(F(s+t)\le F(s)F(t)\) for \(s,t\ge0\). Integrating gives the second moment bound. In particular this applies to a slack under any log-concave law on the body.

Intersect the input with growing cubes centered at the given center. Start with half-width equal to the inner radius divided by \(n\), multiply by \(1+\delta\) with \(\delta=10^{-8}n^{-4}\), and stop on reaching the outer radius. In a maintained chart the mean has norm at most \(1/16\) and covariance is between \(I/2\) and \(2I\). Initially scale the cube to \([-2,2]^n\).

These conditions imply an inner radius \(1/2\) at zero by the slack estimate. For an outer radius, move the body a fraction \(1/(n+1)\) toward any one of its points by homothety. The image retains at least \(1/4\) of the mass. Its mean moves by the same fraction of the distance to that point, and its displacement has norm at most \(\sqrt8\) by the variance in that direction. Thus radius \(10n\) suffices.

The next body is between the old body and its dilation by \(1+\delta\) about the given center in this chart. It has radius at most \(11n\). The added fraction is at most \(n\delta\), so mean and second moment change by at most \(22n^2\delta\) and \(242n^3\delta\) in norm. Its mean has norm below \(1/8\) and covariance lies between \(I/3\) and \(3I\).

\subsection{Obtaining the next chart from volumes alone}\label{obtaining-the-next-chart-from-volumes-alone}

Put \(F=100n\). For \(v=e_i\) and \(v=e_i+e_j\), \(i<j\), obtain the first two moments of \(F+v^\top x\) by adjoining one or two independent intervals

\[                  0\le z\le1+v^\top x/F .\]

Divide the new volume by the original and multiply by the corresponding power of \(F\). Before every volume call translate each added coordinate by \(-1/4\) and scale all coordinates by four, accounting for the determinant.

The lengths are in \([3/4,5/4]\). These bodies contain the unit ball and have radius at most \(60n\). The marginal tilt relative to the old uniform law on the queried body is between \((3/5)^2\) and \((5/3)^2\). Every unit reading has second moment at most \(32(4(5/3)^2+2)<1024\) after scaling. The original normalized slacks had mean at least \(1/2\) before tilting. On the new intervals the mean distance to either end is at least \(3/8\) before scaling, with distances \(1/4,3/4\) at the chosen origin. This proves (1), including for the call without new intervals.

Use relative tolerance \(\zeta=10^{-12}n^{-6}\) for intermediate calls. Normalized powers of order \(l\) have error at most \(10F^l\zeta\). Subtract constant and linear terms and polarize. Allowing dyadic rounding with mesh at most \(\zeta\), the entrywise errors for mean and covariance are at most \(200F^2\zeta\). Thus both norm errors are below \(10^{-4}\). Translate by the estimated mean and multiply by a dyadic approximation to a whitening map for the estimated covariance with operator error \(10^{-3}\). The exact and rounded maps have norm below two, so the triangle inequality restores the chart conditions.

Rational triangular elimination and rounding the inverse square roots of the diagonal entries suffice. The estimated covariance has spectrum in \([1/4,4]\). Rounding matrix entries within \(10^{-4}/n\) therefore needs polynomially many bits. In homogeneous coordinates use a common denominator per chart. Each composition adds at most the local bit length plus \(O(\log n)\) bits. The number of steps is polynomial in \(L\), even for an exponentially large radius ratio. Invert the composite map by minors when transforming the original rows. Finally call for volume to accuracy \(\varepsilon/2\), undo the actual determinant and round to dyadic relative error \(\varepsilon/4\).

\subsection{How many cuts need a separate coordinate?}\label{how-many-cuts-need-a-separate-coordinate}

Imagine replacing one sharp cut by a smooth weight, keeping a second term to restore the missing mass inside the cut. Only that second term adds a direction to the calculation. It has little weight far from the wall. A branch with many corrections can therefore matter only if many walls can be successively close in directions still free. The next lemma bounds the volume of precisely this event. We will use it when we split the rows below.

For a row list let \(W\) at each step be the span of preceding normals. Call a row close at scale \(t\) if

\[                   s_i(x)\le t\|\Pi_{W^\perp}a_i\|.\]

Write \(k_t(x)\) for the longest independent list of successively close rows. We need a tail bound even at tiny error probabilities. No algorithm has to find a longest list.

\textbf{Contact lemma.} Assume the unit ball lies inside the body. Let \(U\ge2^{20}(m+n)\), \(\ell=\lceil\log_2 U\rceil\), \(A=4096\ell\), \(H=2A\) and \(n\ge H^{15}\). For each \(0<t\le1\), outside a fraction \(2U^{-2}\) of the body,

\[               k_t(x)\le 2AHcnt+Z .                          \tag{2}\]

If \(\ell\le\lceil\log_2 n\rceil^2\), take \(c=2\), \(Z=2A^{\lceil\log_2(8\ell)\rceil}\). Otherwise take \(c=\lceil H^{1/4}\rceil\) and \(Z=(1024\ell^3+2)H^2\lceil\sqrt n\rceil\).

Set \(h=2t\) and condition a Gaussian with center \(y\) and covariance \(h^2I\) to lie in \(P\). Denote its mean by \(x\), density by \(p\) and covariance divided by \(h^2\) by \(C\). Differentiation gives \(D_yx=C\succ0\). The log Gaussian mass of \(P\) has Hessian \((C-I)/h^2\), hence \(C\preceq I\). The map takes \(\mathbb R^n\) bijectively onto the interior. For prescribed interior \(x\), minimize the strictly convex

\[       \log\int_P\exp((y^\top(z-x)-\|z\|^2/2)/h^2)\,dz.\]

Integrating over a small ball displaced from \(x\) along \(y\) gives coercivity. The stationary equation is the mean constraint.

\subsection{The same trace pays twice}\label{the-same-trace-pays-twice}

Put \(d=n-\operatorname{tr} C\) and let \(\gamma_i\) be the surface integral of \(p\) on facet \(i\) divided by \(\|a_i\|\), using one representative per facet and zero elsewhere. Integrate \(\nabla p\) and \(\operatorname{div}((z-x)p)\) to obtain

\[ y-x=h^2\sum_i\gamma_i a_i,\qquad
 \sum_i\gamma_i s_i(x)=d,\qquad
 \det C\le 2^{-k_t(x)} e^{-d/2}.                            \tag{3}\]

For the determinant, \(\log\det C\le-d\). Also each witnessing reading has variance at most its squared mean slack. Hadamard\textquotesingle s inequality on their covariance and division by the squared volume of the row parallelepiped give determinant at most \(4^{-k_t(x)}\) on their span. Indeed the successive projected lengths cancel and \(t/h=1/2\). The complementary Schur factor is at most one. Take the geometric mean of the two estimates.

Here is a net in the norm \(\|z\|_*=\max_i|a_i^\top z|\). For any \(m\) vectors of norm at most one, their convex hull with zero, scaled by \(S\), has an \(\eta\)-net with log size at most \(6\ell S/\eta\). For \(S\le\eta\) use zero. Otherwise approximate a point by the average of \(\lceil S/\eta\rceil\) scaled vertices sampled with that mean. Some average has squared error at most \(S\eta\). While a reading errs by more than \(\eta\), adjust by the corresponding signed \(\eta a_i\). Each adjustment reduces squared error by at least \(\eta^2\). Counting the two lists proves the bound.

Restrict \(x\) to \((1-U^{-3})P\), losing at most \(nU^{-3}\). Fix \(0<u<t\). Greedily append eligible independent rows at scale \(u\) until none remain. Let \(W\) be their span, \(q\) their number and \(j=\lfloor d\rfloor\). By (3) the displacement has length at most \(4nU^3\). On \(W\) cover it by a Euclidean \(1/n\)-net of log size at most \(10q\ell\) by ball packing. On the orthogonal complement it belongs to the convex hull of zero and the normalized nonzero projected normals scaled by \(4t^2(j+1)/u\), by maximality and (3). The net just proved with \(\eta=128\ell t^2/u\) costs at most \((j+1)/4\) in log size.

For each pair of net points \(y\) lies in a translate of \((1+1/n+\eta)P\). The list has at most \(m^q\) choices. By the Jacobian (3) the relative mass for fixed \(q,j\) and \(k_t\ge k\) is at most

\[            \exp(1+n\eta+11q\ell+(j+1)/4-j/2-k\log2).\]

Sum over \(q,j\le n\) with \(k=\lceil A(q+1+nt^2/u)\rceil\). Except for mass \(U^{-4}\) on the restricted body,

\[                k_t\le A(k_u+1+nt^2/u).\]

Use successive scales \(t_i=tH^{-i}c^{1-2^i}\). Since \(t_i^2/t_{i+1}=tcH^{1-i}\), the contributions involving \(n\) sum to at most \(2AHcnt\). At depth \(J\) the other contributions are at most \(A^J(2+k_{t_J})\). In the first regime \(t_J<U^{-3}\) for \(J=\lceil\log_2(8\ell)\rceil\), and no row qualifies.

\subsection{Stopping before the last scale}\label{stopping-before-the-last-scale}

In the second regime stop as soon as \(t_J\le1/(128n^2)\). Here \(A^J\le H^2\sqrt n\). Indeed for \(x=\log_H n\) and \(j=\lfloor2+x/2\rfloor\), one has \(j+(2^j-1)/4\ge4j-3\ge2x+1\). It remains to rule out a terminal list of length \(1024\ell^3\).

Observe \(Y=X+\sigma G\) for an independent standard Gaussian \(G\), \(\sigma=1/n\). Except for mass \(U^{-5}\), \(Y\) lies in \((1+4\sigma\sqrt\ell)P\) by Gaussian tails. Condition only on \(Y=y\) for now. The posterior is a restricted Gaussian. On the current slice after \(j\) revelations let \(q_j\) be its unrestricted Gaussian probability of the feasible region, using the projection of \(y\) as center and variance \(\sigma^2\) in the slice. Initially the region is \(P\). Let \(E\) be the subspace of the current conditional covariance with eigenvalues at least \(\sigma^2/2\).

Set \(w_i=\|\Pi_E a_i\|\). Reveal the minimum gap \(\Delta\) of current slacks divided by \(w_i\) and its winning index, ignoring zero weights. Stop if none remain. Break ties between identical normalized gap functions on the current slice by index. Other ties have zero mass. Tighten each right side by \(\Delta w_i\) and fix the winner at equality. Affine slicing gives exactly the stated posterior on the new slice.

Put \(\delta=1/(64n^2)\). The chance of \(\Delta\le\delta\) is at most \(1/32\) at each step. The slack at the conditional mean is at least \(\sigma w_i/\sqrt2\). Contracting a fraction \(2\delta/\sigma\) toward the mean makes each eligible slack greater than \(\delta w_i\). Apart from the Jacobian the integral only increases, by Jensen applied to the density ratio. In the log ratio the linear term about the mean averages to zero and the quadratic term is nonnegative. The lost fraction is at most \(2n\delta/\sigma\).

For prefixes of \(j<\ell\) small gaps we also have \(q_j\ge e^{-8\ell^2}\) outside total loss \(U^{-5}\) in the indicated dilation. Indeed the density of \(y\) is \(q_0/|P|\). For a specified winner the gap density is at most \(\sigma^{-1}q_{j+1}/q_j\) by splitting off the normal direction in the slice. The Jacobian is \(w_i\) divided by the length of the normal projected to the slice, at most one. Telescope and integrate the gaps over \([0,\delta]^j\). The exceptional mass for this \(j\) is at most \(e^{4\sqrt\ell-8\ell^2}(m\delta/\sigma)^j\), which sums to the stated bound.

On these prefixes \(\operatorname{codim}E\le j+11\log(1/q_j)\le89\ell^2\). Indeed replacing the restricted Gaussian by the Gaussian with matching moments only decreases its relative entropy \(\log(1/q_j)\) against the unrestricted law. Each normalized covariance eigenvalue below \(1/2\) contributes more than \(1/11\).

Divide the original witnessing normals by their successive projected lengths to form a matrix \(B\) with \(\det BB^\top=1\). On the restricted body every row has norm at most \(U^3\) by the slack floor. Compression to the row span gives

\[       \det B(\Pi_E+U^{-8}I)B^\top\ge U^{-8\operatorname{codim}E}.\]

If every projected row had norm below \(1/2\), Hadamard would give at most \(2^{-1024\ell^3}\), a contradiction. One current \(w_i\) is therefore at least half the original projected length. Slacks have only decreased, so the witness forces a small gap and precludes stopping. All \(\ell\) gaps must be small, with probability at most \(32^{-\ell}\). Combining losses, including the initial restriction and the at most \(\lceil\log_2(8\ell)\rceil\) scale comparisons, proves the contact lemma.

\subsection{Keeping the right mass}\label{keeping-the-right-mass}

Work in (1), with local relative tolerance \(\epsilon\le1/2\). Put

\[ U=\lceil2^{24}(n+m+D+1/\epsilon)^3\rceil,\qquad
 \ell=\lceil\log_2 U\rceil,\quad T=16\ell .\]

Assume \(n\ge H^{15}\) and choose dyadic \(\beta\le1/16\) with \(4T\beta\le1\). We specify the width at the end.

\subsection{Split a row only when necessary}\label{split-a-row-only-when-necessary}

Return to the repeated face of the cube. As soon as a correction fixes its normal direction, every later copy is an exact test in that coordinate. If a later normal is only nearly parallel, its component in the remaining space is small. We shrink the transition width by the same factor. This keeps the slope in the remaining space under control while making a second correction less likely.

Start with \(S=0\). Process rows in order. If \(a_i\in S\), impose the row exactly. Otherwise choose a dyadic \(h_i\) between \(\beta\|\Pi_{S^\perp}a_i\|\) and twice that value. Split into two terms

\[  t_i=T-s_i/h_i,\quad F_i=\exp(-e^{t_i}),\qquad
  \mathbf1_{\{s_i\ge0\}}(1-F_i).\]

In the second term adjoin \(a_i\) to \(S\). The two terms sum to one on the feasible side. Future widths can depend on the choice. Drop a branch on its \(B_0\)-th such adjunction, with

\[ B_0=\min\{n+1,1+\lceil 2AHcn(4T\beta)+Z\rceil\}.\]

On \(P\) the choices have the interpretation of successive probabilities. Selecting any correction with slack above \(2Th_i\) costs at most \(m e^{-T}\) in probability. Otherwise the corrections witness (2) at \(4T\beta\). Thus the discarded integral on \(P\) is at most \(|P|/U\). At most \(N_0=(m+1)^{B_0+2}\) branches survive.

The correction is log-concave. Its log derivative in \(t_i\) on its allowed interval is \(e^{t_i}/(\exp(e^{t_i})-1)\), decreasing from one to zero. Every factor in the branch is thus log-concave.

Multiply each branch by \(e^{-\kappa |x|^2/2}\) with \(\kappa=U^{-6}\). The loss on the body is at most \(U^{-3}\) relatively. At every exterior point fix the first violated index. Prefix weights sum to at most one, and after any choice the continuation weights sum to at most one. A hard violation kills its prefix. A smooth violation contributes at most \(\exp(-e^T)\). Hence exterior mass is bounded by \((2\pi/\kappa)^{n/2}\exp(-e^T)\), below \(|P|/U\) by the inner ball.

\subsection{A small list predicts the other readings}\label{a-small-list-predicts-the-other-readings}

Let \(\mu\) be a log-concave probability with covariance at most \(1024I\). Let \(\nu\) be full-dimensional and log-concave with finite relative entropy \(D_0\) against \(\mu\). For any finite list of unit-ball vectors, at most \(\lfloor D_0\rfloor\) of their linear readings suffice to predict all by affine functions, with root mean square error at most \(L_0=2^{61}\) under \(\nu\).

Project onto any \(r\)-space. Write \(X,Y\) for independent projected draws with densities \(f,g\), and \(h\) for entropy. Conditioning on \(X\) gives the lower bound below. Comparing with \(f\) and using its log-concavity and data processing gives the upper bound

\[ h(Y)+r\log t\le h((1-t)X+tY)\le (1-t)h(X)+t(h(Y)+D_0).\]

Taking \(t=r/(r+D_0)\) gives \(h(Y)\le h(X)+2r+r\log(1+D_0/r)\). The case \(D_0=0\) is immediate.

For isotropic log-concave \(Z\) and an independent copy \(Z'\), the same comparison gives \(h((Z+Z')/2)\le h(Z)\). By the Poincare and entropy jump theorems cited in the introduction, the jump from \(Z\) to \((Z+Z')/\sqrt2\) is at least \((h(G)-h(Z))/104\) for standard Gaussian \(G\), using gap \(1/25\). It is at most \((r/2)\log2\). Undo whitening for \(Y\) and use \(h(X)\le h(G)+r\log32\) to obtain

\[     (\det\operatorname{Cov}Y)^{1/(2r)}
       \le 32e^2 2^{52}(1+D_0/r)<2^{60}(1+D_0/r).\]

Greedily append a reading if its best affine prediction has error above \(L_0\). After \(r\) choices their covariance determinant exceeds \(L_0^{2r}\) by elimination. It cannot exceed the determinant on their span because the row parallelepiped has volume at most one. This forces \(r<D_0\) whenever \(r>0\).

\subsection{Maximize after taking a section}\label{maximize-after-taking-a-section}

For each branch let \(f\) be its new weight. If \(\int_P f\ge |P|/(UN_0)\), its law restricted to \(P\) is log-concave and has log density ratio at most \(\log(UN_0)\) against uniform \(P\). The remaining branches together contribute at most \(|P|/U\) on \(P\). This argument must precede conditioning on any exact values.

Fix the branch\textquotesingle s final space \(S\). Its smooth rows have readings \(v_i=\beta\Pi_{S^\perp}a_i/h_i\) of norm at most one since the space only grew. Enumerate sublists of length at most \(\lceil\log_2(UN_0)\rceil\) including the empty list. Enlarge \(S\) by the selected readings to \(E\), leaving all widths unchanged. Write \(x=y+z\) with \(y\in E\), \(z\perp E\). For each \(y\) maximize the integral in \(z\) after inserting the product over smooth rows of

\[ \exp(-e^{v_i^\top z-d_i-B}-e^{-v_i^\top z+d_i-B}),\qquad
 B=16L_0(1+\lceil\log_2(2mU)\rceil),\quad |d_i|\le4D+B .\]

Integrate this maximum in \(y\) over a box containing the projection of \(P\). Take the largest such answer over lists. Only then sum over branches.

Each answer is bounded above by the full branch integral. For a significant branch take the predicted list. At each \(y\) its values are known, so predict \(v_i^\top x\) and subtract \(v_i^\top y\). Clip the answer to the permitted center interval. This can only reduce error on \(P\). Simultaneously all prediction errors are below \(B/2\) outside probability \(1/U\). Indeed a centered log-concave error of standard deviation at most \(L_0\) has upper tail at most \(1/4\) at \(2L_0\) and at least \(3/4\) at \(-2L_0\). Each further \(4L_0\) reduces the tail by a factor at least three. Apply this also to the opposite tail and sum over rows. The loss in the product is then at most \(2m e^{-B/2}\le1/U\). These centers witness retention of at least \((1-2/U)\int_P f\). The algorithm needs neither the branch classification nor the regression coefficients. Before numerical errors the sum lies between \((1-4/U)|P|\) and \((1+1/U)|P|\), by multiplying \((1-2/U)\) by the retained fraction \(1-2/U-U^{-3}\) for the lower bound.

\section{A smooth integral and the return to volume}\label{sec:3}

\begin{statementblock}{Lemma}{smooth}{One logarithm of a sum}

Let \(N\ge 10\) bound the dimension \(n\), label count \(p\), norms of all rational data below and reciprocal of the requested additive error. Put \(H=\log(2N)\). Consider

\[ V(y)=\tfrac12 y^\top C y+c^\top y+
 R\log\sum_{i=1}^p \exp(b_i+a_i^\top y),\qquad
 Z_V=\int e^{-V(y)}\,dy .\]

Suppose \(C\) is positive definite with \(\|C^{-1}\|\le N\), \(1\le W\le N\) bounds the Euclidean norms of the slopes \(a_i\), \(R\le N\) and \(R\ge\max(2,(n+H)W^2H^2)\). Suppose the normalized law has covariance at most \(4I\). The value \(\log Z_V\) is computable to the requested accuracy in \(\operatorname{poly}(L)\exp(W\log^{O(1)}N)\) deterministic bit operations. Here \(L\) includes the local data. The proof occupies Sections \ref{sec:4} through \ref{sec:9}.

\prooflink{smooth}{Completion}\end{statementblock}

\subsection{Bounding the center domain}\label{bounding-the-center-domain}

In the application \(n,m\le U\). The parameter \(N\) of the lemma may be a sufficiently large fixed power of \(U\). We replace the many independent exponential factors by a single power. This controls their derivatives even on bad trial centers.

Take \(n,m\le U\), \(U\) as in Section \ref{sec:2}, \(\ell=\lceil\log_2 U\rceil\), \(\kappa=U^{-6}\), \(U^{-1}\le\beta\le1\), and rational \(v_i\) of norm at most one. Use the logits

\[ a_i+v_i^\top z/\beta,\qquad
 \pm(v_i^\top z-d_i)-B,\quad B=O(\ell),\quad |d_i|\le 4D+B ,\]

where \(|a_i|\le U^{16}\), \(D\le60n\). Write \(u_j\) for all these logits and \(Q=\sum_j e^{u_j}\). The free integral we need to maximize over \(d\) is

\[ \int \exp(-\kappa |z|^2/2-Q)\,dz .\]

For this maximum \(I\) the output must lie between \(e^{-O(U^{-4})}I-e^{-U^{10}}\) and \(e^{O(U^{-4})}I+e^{-U^{10}}\). All dimensions here are ambient. The factor for unused Gaussian coordinates is divided out afterward.

Put \(R=U^{80}\). First replace \(e^{-Q}\) by \((1+Q/R)^{-R}\). For \(Q\le U^{20}\) the added log error is at most \(Q^2/(2R)\). Beyond that both factors are at most \(e^{-U^{20}/2}\) by monotonicity. We use a single rational approximation to \(-\log R\) within \(U^{-110}\) shared across all centers and tests. The log integrand changes by at most \(RU^{-110}\) uniformly. This cap is also useful in optimization: the derivative in the entire vector of unshifted logits has first norm at most \(R\).

\subsection{Finding a usable center by linear programming}\label{finding-a-usable-center-by-linear-programming}

Optimize on the projection onto \(d\) of the following rational polytope:

\[ |d_i|\le4D+B,\quad |z_0|_\infty\le U^{12},\qquad
                 u_j(z_0,d)\le 14\ell\quad\text{for all }j .        \tag{1}\]

A center outside this projection costs negligible absolute mass. Inside the spatial box one logit always exceeds \(14\ell\), so \(Q\ge U^{14}\). Outside the box use the Gaussian tail, including its whole normalizing factor. Return zero if (1) is infeasible.

Conversely every feasible center has a witness even after changing its coordinates by at most one in the logits, with the last bound enlarged by one. In a ball of radius \(U^{-2}\) about that witness the quadratic cost for any precision in \([\kappa,1]\) and \(Q\) are each below \(U^{26}\) for large \(U\), since \(\exp(14\ell+2)=O(U^{14/\log 2})\). This gives an integral at least \(\exp(-U^{28})\). This remains true after adding any of the quadratic or linear test potentials below with coefficient in \([0,1]\), enlarging the exponent to \(29\). On \(|v_i^\top z-d_i|>B+40\ell+2\), a protective logit ensures a capped cost at least \(U^{39}\), also after rounding. Integrating the Gaussian with its possible linear tilt bounds the contribution of this set to the normalized second moment by \(e^{-U^{32}}\), using \(\kappa^{-1}=U^6\). Thus for all feasible centers

\[                    \operatorname{Var}(v_i^\top z)=O(\ell^2).\]

In particular there is no promise about the true covariance or the unknown maximizing center. The two protective logits must be included inside the same cap.

\subsection{Recover the chart and maximize the value}\label{recover-the-chart-and-maximize-the-value}

For each requested center restart with quadratic precision one. The covariance there is at most \(I\) by completing the square under linear tilt and log-concavity of marginals. Decrease precision to \(\kappa\) on an inverse-polynomial mesh. All fixed moments and the derivatives of first and second moments in precision are polynomially bounded. For example split at radius \(U^{22}\) and use the last integral lower bound and the Gaussian tail outside, including for tests \(r z_i,r z_i^2,r(z_i+z_j)^2\), \(0\le r\le1\). A derivative is a covariance with the corresponding test. Make each covariance change at most \(1/4\) in operator norm, both across one mesh step and from adding a test with sufficiently small \(r\).

Use identity initially. Then choose a rational chart \(z=P x\) with \(PP^\top\) within \(1/4\) of \(I+\Sigma_{\rm prev}\) by approximate Cholesky, using a previous physical covariance estimate of operator error at most \(1/8\). Thus the current and tested chart covariances are at most \(4I\), \(P,P^{-1}\) have polynomial norms, and \(|P^\top v_i|^2\le 2+\operatorname{Var}_{\rm prev}(v_i^\top z)\). We may use \(W=C(1+\ell)/\beta\). Restore \(\log|\det P|\) in each call. Forward differences of the tested log integrals at \(r=0\) give minus the indicated moments. Their truncation error is bounded by \(r/2\) times a polynomial variance bound. For moment error \(\delta\) choose this below \(\delta/2\) and each log error below \(r\delta/4\). Polarize for cross terms, taking \(\delta\) inverse polynomial to allow products of means, rounding and operator error. No test is used as the next base point. Reserve half the tolerance of every log value and every covariance entry for dyadic rounding before using it in another call. Thus the bit size of a returned optimizer or matrix denominator never feeds recursively into the next chart.

Finally the log integral as a function of centers is concave by joint log-concavity. Its gradient and Hessian are bounded by polynomials since each first partial of the exponent costs at most \(R\) and each second partial at most \(2R\) before integration. Estimate its gradient by forward differences using the extra unit of center tolerance above, always with fresh charts. Maximize by linear optimization on (1), keeping the witness as a variable. Explicitly, with diameter bound \(D_1\ge1\) for the center box, gradient error \(\eta/(8D_1)\) and Hessian bound \(L_1\ge1\), move a fraction \(\theta=\min(1,\eta/(2L_1D_1^2))\) toward an LP maximizer of the estimated linearization. A current deficit \(g\) becomes at most \((1-\theta)g+\theta\eta/2\). Polynomially many steps suffice at \(\eta=U^{-5}\) since the starting deficit is polynomial. LP vertices have polynomial bit size, and repeated rational averages add polynomial bit lengths. This also handles projection domains of empty interior. All powers used in the calls can be set before choosing the polynomial bound \(N\).

For each invocation, treat the constant one as another label with zero slope. The precision, data magnitudes, accuracy requirements and number of labels are bounded by fixed powers of \(U\). Since \(n\le U\), \(W=O(U^2)\) and \(R=U^{80}\), the required inequality on \(R\) holds for sufficiently large \(U\). A fixed initial range can be included by enlarging \(U\) throughout.

\subsection{Thin cells and recovery}\label{thin-cells-and-recovery}

We now account for the remaining exact directions. For each branch and each candidate sublist choose a rational orthogonal basis of \(E\) as columns of \(V\) with lengths in \([1,2]\) by exact orthogonalization and dyadic scaling. Use the original rows to specify the span, since the added projections differ from scaled original normals by elements of \(S\). Minors bound all bit lengths, including widths even for almost parallel rows. Put \(r=\dim E\) and write \(x=Vy+z\), \(y\in[-D,D]^r\), \(z\in E^\perp\). This box keeps every projection of \(P\). Include the factor \(\sqrt{\det V^\top V}\). Project the free row vectors onto \(E^\perp\) and integrate over the full ambient Gaussian, dividing by \((2\pi/\kappa)^{r/2}\). This gives the integral of this section with rational slopes and no irrational coordinates. The exact and residual tests depend only on \(y\). The center domain is the same for every \(y\).

Clip the exposed intercepts \(T-s_i(y)/h_i\) of ordinary and correction logits to \([-U^{16},U^{16}]\) before the free integration. On the free ball of radius \(U^{12}\) the moving part is at most \(U^{13}\). Clipping a very negative ordinary logit changes its factor by at most \(2e^{-U^{16}/2}\), and clipping a very positive one leaves both weights below \(e^{-U^{16}}\). The corresponding statements for a correction hold with complementary factors and no moving part. These are absolute estimates before the cap. Keep protective pairs even on clipped rows.

Use mesh \(U^{-110}\) for the affine logits and exposed coordinates, with cuts at the original hard boundaries. On each cell the cap log error from rounding is at most \(RU^{-110}\). A nonzero correction has log derivative at most one. For its numerical value with \(t<-100\ell\) use log value \(t+O(e^t)\) and for \(t>100\ell\) use zero log value up to negligible error. On the remaining interval \(e^t\) is polynomially bounded and bounded below by an inverse polynomial. The exponential series with range reduction gives the required accuracy. The tail of the free Gaussian, \(e^{-U^{10}}\) errors from the single cap and all clipping errors remain negligible when summed using the \(e^{U^4}\) volume and multiplicity bounds proved below. Polynomially small relative errors pass through maxima and positive sums. All nonzero retained integrals and simplices have polynomial log size by the witness and minor bounds.

Freeze the outer Gaussian at a rational interior point of the cell, with log error below \(U^{-15}\). The correction support boundaries are included among the cuts. In the free integral project each \(v_i\) onto \(E^\perp\) after assigning its exposed part to the ordinary intercept. The center retained in the protective pair is already a prediction of just the free part.

There are \(U^{O(1)}\) hyperplanes. Successive insertion with rational linear programming to check nonempty interiors gives \(U^{O(r+1)}\) cells by the arrangement recurrence in one lower dimension. Intersect subsets of at most \(r\) independent hyperplanes to find faces. Cone faces recursively from their vertex averages. Each maximal flag can be encoded by adding one defining hyperplane per dimension drop, giving \(U^{O(r)}\) simplices per cell. Use determinant volumes. Lower-dimensional boundaries carry no mass. For \(r=0\) just evaluate the single point. The same construction on the original rows gives exact volume in \(\exp O(n\log(2m))\operatorname{poly}(L)\) time.

Each of the outer volume, Gaussian normalization, branch count and reciprocal of \(|P|\) is at most \(\exp(U^4)\) by Section \ref{sec:2}, (1) and \(B_0\le n+1\). Integrate the uniform additive error over the box before summing branches. Taking a maximum over lists adds no multiplicity to that error. Nonzero retained terms have log magnitudes polynomially bounded in \(U,L\) by the feasible-center witness and the cell volumes. Indeed an interior cell contains the simplex spanned by some \(r+1\) affinely independent cell vertices. Minors give polynomial bit bounds on those vertices, hence a lower bound on the simplex volume even if the sum over the cell has a much larger denominator. Range reduction and Taylor summation give relative accuracy \(U^{-4}\) for assembled positive factors. Products of written denominators suffice for exact rational summation within polynomial work in total written size. Together with the mass bounds this gives local relative error below \(\epsilon\), allowing final rounding.

\begin{namedproof}{Theorem}{main}{Completion of the proof}

Take \(\beta\) dyadic between \(1/(2\sqrt n)\) and \(1/\sqrt n\) in the large regime. The number of exposed directions is \(O((B_0+1)\ell)\), and the branch count has logarithm \(O((B_0+1)\ell)\). A prediction list has at most \(\lceil\log_2(UN_0)\rceil=O((B_0+1)\ell)\) entries with at most \(m\) labels per entry. Hence its enumeration costs \(O((B_0+1)\ell^2)\) in log work. Counting the branches, lists and cells with \(T=16\ell\) gives log cost

\[ O(n\beta\ell^5 c+(Z+1)\ell^2)
       +\beta^{-1}\ell^{O(1)} .\]

Here \(c,Z\) are those of the contact lemma, so \(c=O(\ell^{1/4})\) and \(Z=O(\sqrt n\,\ell^5)\) up to an absolute multiplier in both regimes. In the first regime use \(\exp O(\log^2(2\ell))=n^{o(1)}\) there. For \(n<(8192\ell)^{15}\) exact triangulation costs \(\exp O(\sqrt n\,\ell^9)\) beyond polynomial factors. This proves the claimed accounting, since the moving coordinates use only polynomially many such calls and \(\ell=O(\log(4md/\varepsilon))\).\end{namedproof}

\section{A filter that controls the full product}\label{sec:4}

The accounting so far assumes Lemma \ref{thm:smooth}. A natural candidate for the change of variables in that lemma is the polynomial obtained by discarding all high Hermite degrees of the exact transport. The difficulty is that we want to multiply its Jacobian by test polynomials. A small error on its own can be large after multiplication. We keep the low degrees exactly and taper the rest, so that the product can be controlled too.

Use standard Gaussian measure in any dimension \(n\), with Euclidean or Frobenius norms inside \(L^2\). Write \(\Pi_k\) for Hermite projection through degree \(k\). For \(k\ge1\) there is an explicit integer \(D=O(k\log^2(2k))\) with the following property. Let \(T\) be a Gaussian Sobolev map with square integrable values and first derivatives, and suppose its Jacobian \(G=DT\) is symmetric with \(aI\preceq G\preceq BI\) almost everywhere, \(0<a\le B\). There is a polynomial map \(U\) through degree \(D+1\) with \(A=\operatorname{sym}DU\) such that

\[ \Pi_{2k} A=\Pi_{2k}G,\qquad
 \|U-T\|_2\le\|(I-\Pi_{2k+1})T\|_2,\qquad
 \|A-G\|_2\le\|(I-\Pi_{2k})G\|_2 .\]

The following constraints are linear matrix inequalities in \(U\) and hold at this witness for every vector polynomial \(q\) through degree \(k\).

\[ a\|q\|_2^2\le \mathbb E q^\top A q\le B\|q\|_2^2,\qquad
                 \|A q\|_2\le 4B\|q\|_2.                     \tag{1}\]

The second bound is on the \textbf{full product} through degree \(D+k\). The first pair alone tests only the compression to degree \(k\). This statement makes no assertion of pointwise positivity for \(A\). The test degree in (1) is \(k\), even though \(A\) can have higher degree.

\subsection{A filter with summable Fourier differences}\label{a-filter-with-summable-fourier-differences}

Set \(l=1+\lceil\log_2 k\rceil\), \(D=2^{18} k l^2\), \(A_0=8\lceil\sqrt{k(D+k)}\rceil\). On the integers let \(h\) be the convolution of the indicator of \([-\lfloor D/3\rfloor,\lfloor D/3\rfloor]\) with the uniform probability on \([-\lfloor D/6\rfloor,\lfloor D/6\rfloor]\). Let \(X_t\) be independent uniform integers from zero through \(\lceil A_0/t\rceil-1\) for \(1\le t\le k\). Define

\[        w_s=\mathbb E h_{s-2\sum_t X_t},\qquad
        \Delta w_s=w_{s-2}-w_s .\]

These are deterministic rational weights given by finite convolution. Since \(2\sum_t X_t\le2A_0 l<D/12\), they lie in \([0,1]\), equal one for \(0\le s\le2k\) and vanish for \(s\ge D-k\).

For the Fourier transform on the circle with normalized measure, Parseval and Cauchy-Schwarz give \(\|\widehat h\|_1\le2\) by the ratio of interval lengths. A difference on a uniform law of \(2X_t\) has total variation norm at most \(2t/A_0\) by cancellation of the interior points. Apply \(r\) differences to distinct laws in the convolution, using \(t=1,\ldots,r\), to get

\[         \|\widehat{\Delta^r w}\|_1\le2r!(2/A_0)^r,
                  \quad 0\le r\le k.                        \tag{2}\]

\subsection{A dimension independent product bound}\label{a-dimension-independent-product-bound}

For any bounded matrix field \(G\) of operator norm at most \(B\), let \(G^\sharp\) be its Hermite expansion multiplied in degree \(s\) by \(w_s\). For vector polynomials \(q,z\) through degrees \(k,D+k\) write their pure degree components as \(q_i,z_j\). The filtered product identity gives

\[ \mathbb E z_j^\top G^\sharp q_i
   =\sum_{r=0}^{\min(i,j)}
      \frac{\Delta^r w_{i+j}}{r!}
      \mathbb E\sum_{|I|=r}(\partial_I z_j)^\top G\partial_I q_i ,\]

with ordered index tuples \(I\). To see this, use the generating functions \(F_u(x)=e^{u^\top x-|u|^2/2}\). In \(F_u F_v=e^{u^\top v} F_{u+v}\) a term with \(t\) contractions has Gaussian degree \(i+j-2t\) in bidegree \((i,j)\). Pairing \(r\) derivatives introduces the factor \((u^\top v)^r\), multiplying its coefficient by \((t)_r=t(t-1)\cdots(t-r+1)\). Summing with the displayed weights gives \((1+\Delta)^t w_{i+j}=w_{i+j-2t}\). Coefficient extraction proves the identity for all entries.

Sum in \(i,j\) by Fourier inversion of \(\Delta^r w\) before taking absolute values. The phase factors \(e^{\mathrm{i}\theta i}\) and \(e^{\mathrm{i}\theta j}\), with the imaginary unit in the exponential, multiply the pure degree components separately. Each such rotation is an isometry by orthogonality. The order-\(r\) derivatives of the resulting polynomials have second norms at most \(k^{r/2}\|q\|_2\) and \((D+k)^{r/2}\|z\|_2\), respectively, by the Hermite falling factorial formula. Cauchy-Schwarz for the complex bilinear pairing and (2) therefore give

\[ |\mathbb E z^\top G^\sharp q|
 \le 2B\|q\|_2\|z\|_2
       \sum_{r=0}^k (2\sqrt{k(D+k)}/A_0)^r
 \le 4B\|q\|_2\|z\|_2 .\]

The entire product is in the test space for \(z\). This proves the desired operator estimate.

Take \(U\) with the mean of \(T\) and degree-\(j\) components of \(T\) multiplied by \(w_{j-1}\) for \(j\ge1\). Differentiation lowers degree by one, also for the coefficients of weak derivatives by Gaussian integration by parts. Thus \(DU=G^\sharp\). The error claims follow from the plateau and contraction of the filter. Since \(q q^\top\) has degree at most \(2k\), the two quadratic comparisons follow by testing the original \(G\). The product bound proves the last part of (1).

\subsection{Linear matrix inequalities and a resolvent test}\label{linear-matrix-inequalities-and-a-resolvent-test}

Use unnormalized Hermites, write \(M_j\) for the positive diagonal Gram matrix of vector polynomials through degree \(j\) and let \(C\) be the coefficient matrix for \(q\mapsto A q\) from degree \(k\) through degree \(D+k\). Let \(H\) have entries \(\mathbb E e_i^\top A e_j\) for the vector basis through degree \(k\). Both \(C\) and \(H\) are linear in the unknown coefficients of \(U\). The constraints are exactly

\[   a M_k\preceq H\preceq B M_k,\qquad
   \begin{pmatrix}
      16B^2 M_k & C^\top\\ C & M_{D+k}^{-1}
   \end{pmatrix}\succeq0 .\]

For rational \(a,B\) the data are rational by Hermite multiplication and differentiation. All moment orders are at most \(2(D+k)\) and the entries have polynomial bit length in the written system and input, since the unnormalized basis uses integer factorials. This describes the constraints only. Interior slack for an optimization can be provided by using strict outer bounds \(0<a'<a\le B<B'\) in their place. The constant Jacobian \((a+B)I/2\) then has strict slack in these constraints.

For \(s\ge0\) and any feasible \(A\) for (1), define

\[ J_s(A)=\sup_{\deg Q\le k}
   \mathbb E\operatorname{tr}(2Q-Q^\top(A+sI)Q),\qquad
 Z=(G+sI)^{-1}.\]

The columns are independent quadratic optimizations. Each epigraph has a Schur complement with positive block \(H+sM_k\) and linear term given by pairing with a constant basis vector. For the witness, \(\Pi_{2k} A=\Pi_{2k} G\) gives \(J_s(A)\le\mathbb E\operatorname{tr} Z\) by completing squares. For every feasible point test \(Q=\Pi_k Z\). Then

\[ J_s(A)\ge
 \mathbb E\operatorname{tr}(2Z-Z^\top(A+sI)Z)
 -\left(2\sqrt n+\frac{2(4B+s)\sqrt n}{a+s}\right)
          \|(I-\Pi_k)Z\|_2 .\]

Indeed the quadratic difference pairs \(Q-Z\) with \((A+sI)(Q+Z)\). Use (1) on the columns of \(Q\), and on constants to get \(\|A\|_2\le4B\sqrt n\). For the term \(AZ\) use the pointwise operator bound \(1/(a+s)\) on \(Z\). Thus only the second norm tail of the true inverse is required in this comparison.

\section{Computing a normalizing constant by tests of squares}\label{sec:5}

The normalizing constant is hidden in the distribution we want to reach. Instead of guessing the constant, we optimize over maps. Two costs compete. Sending points far into the target raises the potential cost. Compressing them to avoid that cost incurs a penalty through the Jacobian. At the exact transport the first variations cancel. We will use the cancellation to bound the objective for every feasible polynomial and the filter to show that one polynomial comes close.

Consider

\[ V(y)=\tfrac12 y^\top C y+c^\top y+
 R\log\sum_{i=1}^p \exp(b_i+a_i^\top y),\qquad
 Z_V=\int_{\mathbb R^n}e^{-V(y)}dy .\]

Use rational data with \(C\) positive definite and \(R>0\). Let \(N\ge10\) dominate \(n,p\), the data norms, \(1/R\), \(\|C^{-1}\|\) and the inverse requested additive error in \(\log Z_V\). This version charges for \(p\) in the required tail accuracy.

Let \(T\) be the convex gradient transport from standard Gaussian to \(e^{-V}/Z_V\), \(G=DT\). Use rational bounds \(aI\preceq G\preceq BI\), \(a\le1\le B\), with \(a^{-1},B\) polynomial in \(N\). These follow from the curvature bounds since the Hessian of the log sum is a covariance. Take expectations on standard Gaussian space. Let \(\pi_i\) be the soft probabilities at \(T\), and \(\Pi_k\) orthogonal Hermite projection. Use second norms with the Euclidean or Frobenius norm on the outputs.

Suppose the following functions have tail beyond a given degree \(k\ge1\) at most \(\delta\) in second norm, for sufficiently small inverse polynomial \(\delta\) in \(N,k\).

\[ T,\quad (G+sI)^{-1},\quad \pi_i,\quad y_{is}=\pi_i/(\pi_i+s).
                                                               \tag{1}\]

Only polynomially many positive rational \(s\) are needed, specified below. Use \(D=O(k\log^2(2k))\). Then the deterministic cost to approximate \(\log Z_V\) is polynomial in the data bit length, \(N\) and \(\binom{n+O(D)}{O(D)}\). No transport coefficients or samples are input. Section \ref{sec:9} reduces these tails to derivatives on bounded covariance flat charts.

\subsection{Why the Jacobian need only be tested weakly}\label{why-the-jacobian-need-only-be-tested-weakly}

Write \(H_\gamma=n\log(2\pi e)/2\). Change of variables gives \(\mathbb E[V(T)-\log\det G]=H_\gamma-\log Z_V\). For a polynomial competitor \(U\) write \(X=\operatorname{sym}DU\). Then

\[ \mathbb E\langle\nabla V(T),U-T\rangle
     =\mathbb E\operatorname{tr}(G^{-1}(X-G)).                \tag{2}\]

Integrate the divergence of \((U-T)\circ T^{-1}\) against the target. Lipschitz bounds in both directions and Gaussian tails justify removing cutoffs. Symmetry of \(G^{-1}\) gives the formula. Thus the supporting planes for the two costs cancel.

Use a degree \(D+1\) vector polynomial \(U\) of polynomially bounded second norm. For every vector polynomial \(q\) through \(k\) impose

\[  (a/2)\|q\|_2^2\le\mathbb E q^\top X q\le 2B\|q\|_2^2,
      \quad \|Xq\|_2\le M\|q\|_2,                            \tag{3}\]

where \(M\) is twice a polynomial bound from Section \ref{sec:4}, at least \(4B\). The last norm uses the \textbf{full product}. A witness \(U_*\) filters \(T\) with the degree multiplier shifted by one, keeping its mean. Then \(X_*=G^\sharp\) agrees with \(G\) through degree \(2k\) and satisfies (3). The witness differs from \(T\) by at most \(2\delta\) in second norm. Choose the norm budget to exceed twice the bounds for \(T\) and the identity. Indeed integrating \((y-y_0)\cdot\nabla V(y)\) about the mode gives a polynomial second moment by strong convexity, and \(\|y_0\|\le\|C^{-1}\|\|\nabla V(0)\|\).

\subsection{The inverse matrix test}\label{the-inverse-matrix-test}

Use positive quadrature in \(s\) on \((0,\infty)\) of

\[ \sup_{\deg Q\le k}\ \mathbb E\operatorname{tr}
           (2Q-Q^\top (X+sI)Q)-\frac n{1+s}.                 \tag{4}\]

At the witness this is at most \(\mathbb E\operatorname{tr}(G+sI)^{-1}-n/(1+s)\) by matching moments and completing squares. At any feasible \(X\) use \(Q=\Pi_k Z_s\) with \(Z_s=(G+sI)^{-1}\). By the inverse test at the end of Section \ref{sec:4}, replacing \(Q\) by \(Z_s\) costs polynomial times \(\delta\) on a polynomial range of \(s\), using \(M\) in place of \(4B\). This is where a bound on the full product \(XQ\), including its high degrees, is needed. The resulting expression equals the value for \(G\) minus \(\mathbb E\operatorname{tr}((X-G)Z_s^2)\). Integration gives \(-\mathbb E\log\det G\) minus the right side of (2), since \(\int_0^\infty Z_s^2 ds=G^{-1}\).

For the two comparison expressions the omitted tail above \(S\ge1\) is bounded by \([n(B+1)+\sqrt n(\|X\|_2+\sqrt n B)]/S\). On \([0,S]\) their derivatives are bounded by \(n(1+a^{-2})+2\sqrt n(\|X\|_2+\sqrt n B)a^{-3}\). Use equal positive midpoint weights with \(S\) and inverse mesh polynomially large. No pointwise logarithm of \(X\) is needed.

\subsection{The soft maximum test}\label{the-soft-maximum-test}

For \(0<t\le1\) the identity

\[ t\log t=\int_0^\infty \left(\frac{t^2}{t+s}-\frac{t}{1+s}\right)\frac{ds}{s}\]

follows by partial fractions. Use \(s_0=\eta\), ratio \(1+\eta\), weights \(\eta\), ending just before the first point at least \(1/\eta\), where \(\eta\) is a small inverse polynomial in \(N,k\). Include the additional square root test below in (1). In the inner maximization take scalar polynomials \(m_i\) of degree at most \(D\) satisfying \(\sum_i m_i=1\) exactly, weak nonnegativity on squares through \(k\), and \(\|m_i q\|_2\le M\|q\|_2\) through \(k\). For every label and grid point impose

\[ d_{is}\ge \mathbb E[2m_i q-(m_i+s)q^2]\quad(\deg q\le k),
             \quad 0\le d_{is}\le 3 .\]

Maximize

\[ \mathbb E\sum_i m_i(b_i+a_i^\top U)
 -\sum_{i,s}\eta\left(d_{is}-\frac{\mathbb E m_i}{1+s}\right). \tag{5}\]

Use \(m_i=\pi_i^\sharp\) with the same unshifted filter for all children. Matching low moments permits \(d_{is}\) equal to \(\mathbb E[\pi_i^2/(\pi_i+s)]\). Thus (5) is at least \(\mathbb E\log\sum_i\exp(b_i+a_i^\top T)\) plus \(\mathbb E\sum_i\pi_i a_i^\top(U-T)\), up to polynomial losses times \(\delta\) and the grid error. For the linear pairing use \(\|m_i-\pi_i\|_2\le2\delta\).

For the opposite comparison at \(U_*\), test every feasible \(m_i\) with \(q=\Pi_k y_{is}\). As in (4), replacing by \(y_{is}\) costs polynomial times \(\delta\) per index by the full product bound and \(|y_{is}|\le1\). There is no factor \(1/s_0\).

For \(t=\pi_i\) and \(y=t/(t+s)\) the penalty integrand resulting from this test is

\[ m_i(2y-y^2-1/(1+s))-s y^2\]

against \(ds/s\). The integrals of the two coefficients \(2y-y^2-1/(1+s)\) and \(s y^2\) are \(1+\log t\) and \(t\). This follows by differentiating the scalar identity and integrating \(t^2/(t+s)^2\). Above \(1/\eta\) both tails cost \(O(\eta)\). Both integrands and their derivatives in \(\log s\) are bounded absolutely, so replacing \(d\log s\) by the stated grid with weights \(\eta\) costs \(O(\eta\log(2/\eta))\). Here and below a coefficient paired with \(m_i\) costs at most \(M\) times its second norm.

At zero the \(sy^2\) integral loses at most \(\eta\). For the other coefficient a uniform absolute bound cannot work when \(t\) is tiny. Introduce

\[ Z_i=\sqrt{\log(1+\eta/\pi_i)-\eta/(\pi_i+\eta)} .\]

Indeed the omitted first integral is exactly \(\log(1+\eta)-Z_i^2\). In the lower bound on the entropy this adds \(\mathbb E m_i Z_i^2\) up to an \(O(\eta)\) error. It is enough that this pairing is almost nonnegative. Use \(q=\Pi_k Z_i\) and weak positivity for \(q^2\). The difference costs at most \(\delta(\|m_i q\|_2+\|m_i Z_i\|_2)\). The first term is controlled by (3)\textquotesingle s scalar product bound on \(m_i\). For the second, \(Z_i^2\) grows at most linearly in the Gaussian norm with polynomial coefficients by the Lipschitz bound on \(T\) and its mean. Since \(m_i\) has degree at most \(D\), the Hermite recurrence gives \(\|x_j m_i\|_2\le 2\sqrt{D+1}\|m_i\|_2\) in every coordinate.

For the witness \(m_i=\pi_i^\sharp\) the first scalar identity itself loses \(O(\eta)\) at zero since \(|t^2/(t+s)-t/(1+s)|\le s\). Its derivative and value in the log variable are bounded. Thus all grid errors are at most \(O(p(M+1)\eta\log(2/\eta))\) after summation. Since \(\sum m_i=\sum\pi_i=1\), the lower estimate for the penalty at any feasible point is \(\mathbb E\sum_i m_i\log\pi_i\) up to these errors and polynomial losses times \(\delta\). The quantity \(b_i+a_i^\top T-\log\pi_i\) is independent of \(i\). Using the \(L^2\) proximity of \(U_*\) to \(T\) now bounds (5) from above at \(U_*\) by the true expected log sum up to the same errors.

\subsection{A single semidefinite program}\label{a-single-semidefinite-program}

Minimize the expected quadratic and linear potential at \(U\) plus the quadrature of (4) and \(R\) times (5). At any feasible \(U\) the lower supporting estimates and (2) give a lower bound by \(H_\gamma-\log Z_V\) up to the estimated errors. At \(U_*\) the upper estimates and Cauchy-Schwarz for the quadratic term give the reverse bound. Set the inverse matrix mesh and \(\eta\) first and then \(\delta\) so that after summation the errors are below \(1/(4N)\). Only inverse polynomial tolerances in \(N,k\) are required. Optimize to \(1/(4N)\) and subtract from \(H_\gamma\) evaluated to the same accuracy.

All constraints are rational linear matrix inequalities after the Schur complement constructions in Section \ref{sec:4}. Use a scalar epigraph for the expected quadratic, via the inverse of its positive definite coefficient matrix. Eliminate the last \(m_i\) using the polynomial identity. The inner constraints have no dependence on \(U\). With unnormalized Hermites, the Gaussian moment entries, inverses of rational Gram matrices, powers in the geometric grid and coefficients all have polynomial bit length in the explicit program size and data length. Norms of all polynomial unknowns are bounded by the tests on constants and the chosen radius for \(U\). The resolvent epigraphs can be capped strictly above \(2n/a+1\) by (3), and the quadratic epigraph above its bound on that ball. Take \(M\) at least \(8B\). The identity and large epigraph variables strictly satisfy the outer constraints. Constants \(m_i=1/p\), \(d_{is}=2\) strictly satisfy the inner constraints.

Write the inner optimization as a maximum of \(c_0(U)+c(U)^\top z\) with \(A_0+\sum z_j A_j\succeq0\), including redundant strict box bounds \(\pm z_j\le D_0\) with \(D_0\) a rational larger than the coefficient bounds. Strong semidefinite duality gives the minimum of \(c_0(U)+\langle A_0,Y\rangle\) subject to

\[       Y\succeq0,\quad \langle A_j,Y\rangle=-c_j(U).\]

Use these variables in the outer minimization. A rational strictly positive solution at the strict outer point is immediate. Start with identity on every block, then increase one of the two box multipliers for each \(j\) to satisfy its equality. The coefficients of the objective remain affine because \(A_0\) is fixed. A uniform trace cap can be added without changing the minimum. Indeed the slack at the strictly feasible constant \(z_0\) dominates \(\tau I\) for rational \(\tau>0\) of polynomial bit length by the determinant bound. At an optimal dual solution, \(\tau\operatorname{tr}Y\) is at most the difference between the inner optimum and its objective at \(z_0\). The boxes and the bound on \(U\) give an explicit uniform upper bound. Choose the cap larger also than the trace at the strict point.

Include strict redundant rational boxes on all remaining free coordinates as well, and regard the full block slack as a variable in its rational affine hull. The boxes make the conversion injective. Elimination and determinants bound the outer radius and the reciprocal of a relative inner radius about the rational strict point by numbers of polynomial bit length. Thus \href{https://arxiv.org/pdf/1507.03549v2\#page=2}{de Klerk and Vallentin, Theorem 1.1} applies directly. The program size is polynomial in \(N\), data length and \(\binom{n+O(D)}{O(D)}\) where \(D=O(k\log^2(2k))\).

It remains to establish the Gaussian tails in (1) with the additional square root test. We first estimate one derivative, then obtain the logarithmically many orders needed for inverse polynomial error.

\section{Which derivatives cost the square root of a slope?}\label{sec:6}

Consider first the Jacobian. Uniform convexity supplies a bound which deteriorates as the quadratic term tends to zero. We will use covariance to control the typical Jacobian even when that uniform estimate is very large. A second estimate will identify the curvature available in each direction.

\subsection{The matrix moment bound}\label{the-matrix-moment-bound}

Write \(\gamma\) for standard Gaussian measure on \(\mathbb R^n\). Let \(T=\nabla\phi\) be its Brenier transport to a probability law \(\mu\) proportional to \(e^{-V}\) on the whole space. Use smooth \(V\) with \(0<\kappa I\preceq D^2 V\preceq K I\) for finite constants, which can vary with the instance. Put \(G=DT\) and \(\sigma^2=\|\operatorname{Cov}(\mu)\|_{\rm op}\). For integers \(p\ge1\),

\[             \mathbb E_\gamma\operatorname{tr}G^p
                       \le n(C\sigma p)^p .                    \tag{1}\]

In particular the \(L^p\) norm of \(\|G\|_{\rm op}\) is at most \(C\sigma(p+\log(2n))\). No power of the inverse curvature floor appears here. This is useful when the covariance was already controlled by the choice of chart.

We use \href{https://arxiv.org/pdf/1604.04165\#page=13}{Caffarelli\textquotesingle s bound as recalled by Klartag and Kolesnikov, p. 13} in both directions. Thus \(K^{-1/2}I\preceq G\preceq\kappa^{-1/2}I\). The map and its inverse have smooth representatives. Indeed the bounds give uniform ellipticity in the almost everywhere Monge-Ampere equation

\[               \log\det G=V(T)-|x|^2/2+\mathrm{constant}.\]

The convex potential is \(C^{1,1}\) with locally Lipschitz right side, so interior Evans-Krylov regularity and Schauder bootstrapping apply. Equivalently one can first extend the log determinant from the indicated matrix interval by the infimum of its supporting planes there to have a globally uniformly elliptic concave equation. The smooth strongly convex potential gives a diffeomorphism.

\subsection{The metric and its spectral gap}\label{the-metric-and-its-spectral-gap}

Use the Hessian metric of \href{https://arxiv.org/abs/1201.2342}{Kolesnikov}. Write \(\operatorname{div}_\gamma v=\operatorname{div}v-x\cdot v\) and

\[ Lf=\operatorname{div}_\gamma(G^{-1}\nabla f)
      =\operatorname{tr}(G^{-1}D^2 f)-\nabla V(T)\cdot\nabla f,
 \quad \Gamma(f)=\nabla f^\top G^{-1}\nabla f .\]

The second equality follows by differentiating the log determinant and using symmetry of the third derivatives. For smooth compactly supported \(f\) take \(v=G^{-1}\nabla f\). Two Gaussian integrations by parts give

\[       \mathbb E(Lf)^2=\mathbb E|v|^2+\mathbb E\operatorname{tr}((Dv)^2)
                         \ge\mathbb E|v|^2.\]

Indeed \(G Dv=D^2 f-D_vG\) is symmetric, so \(Dv\) is similar to a symmetric matrix. The vector \(v\) is precisely the gradient of \(f\circ T^{-1}\) evaluated at \(T\). By the \href{https://arxiv.org/pdf/2610.05474\#page=2}{log-concave Poincare inequality, Bizeul, Klartag and Lehec, Theorem 1.1 and (3)} we have \(\operatorname{Var}_\gamma f\le C\sigma^2\mathbb E(Lf)^2\). Consequently \(\mathbb E\Gamma(f)=-\mathbb E f Lf
\le C\sigma\mathbb E(Lf)^2\). For any smooth \(u\) of finite second moment and energy,

\[       |\mathbb E u Lf|^2\le C\sigma\mathbb E\Gamma(u)\mathbb E(Lf)^2,
       \qquad
       \operatorname{Var}_\gamma u\le C\sigma\mathbb E\Gamma(u). \tag{2}\]

For the second assertion the range of \(L\) on compact tests is dense in centered \(L^2(\gamma)\). An orthogonal function is weakly harmonic and smooth by interior elliptic regularity. Testing against itself times a squared cutoff bounds its energy in the ball of radius \(r\) by \(C_\kappa' r^{-2}\) times its squared norm, with a finite constant depending on the ellipticity bounds. Send \(r\) to infinity.

\subsection{Keep the matrix powers inside the trace}\label{keep-the-matrix-powers-inside-the-trace}

Twice differentiating the log determinant gives

\[        LG=G D^2V(T)G+\mathcal C-I,\qquad
        \mathcal C_{ij}=\operatorname{tr}
          (G^{-1}\partial_i G\,G^{-1}\partial_j G).            \tag{3}\]

Here \(\mathcal C\succeq0\). These formulas require no global higher derivative assumption. In fact \(\operatorname{tr}\mathcal C\) controls \(\|DG\|_{\rm HS}^2\) up to the fixed ellipticity bounds. Integrate the trace of (3) against a smooth squared cutoff equal to one on radius \(r\), vanishing beyond \(2r\), with first derivative \(O(1/r)\) before squaring. Integration by parts costs at most half the cutoff integral of \(\operatorname{tr}\mathcal C\) plus \(O_{n,\kappa,K}(1/r^2)\) by Cauchy-Schwarz. Thus \(DG\) is square integrable and all bounded matrix tests below follow by removing the cutoff.

For \(p\ge2\) integrate (3) against \(G^{p-1}\) in trace. Writing \(B_j=D_{G^{-1/2}e_j} G\) for the directional derivative at that point, the result gives

\[ \mathbb E\sum_j\operatorname{tr}
          (B_j\,D(G^{p-1})[B_j])\le\mathbb E\operatorname{tr}G^{p-1},\]

where the derivative in brackets acts on matrices. In an eigenbasis each entry of the derivative of a power is the entry of \(B_j\) times the scalar divided difference. By Cauchy-Schwarz on the interval between positive \(x,y\),

\[ \left(\frac{x^{p/2}-y^{p/2}}{x-y}\right)^2
 \le\frac{p^2}{4(p-1)}\frac{x^{p-1}-y^{p-1}}{x-y}.\]

Take limits at equality. Applying (2) entrywise to \(G^{p/2}\) now yields

\[ \mathbb E\operatorname{tr}G^p
 \le\operatorname{tr}((\mathbb E G^{p/2})^2)
           + C\sigma p\,\mathbb E\operatorname{tr}G^{p-1}.\]

For any unit \(a\), \(\mathbb E a^\top G a
=\mathbb E(a^\top x)(a^\top T)\le\sigma\) by Gaussian integration by parts. The block Gram matrix of \(G^{1/2}\) and \(G^{(p-1)/2}\) stays positive semidefinite after expectation. By the Schur complement \((\mathbb E G^{p/2})^2
\preceq\sigma\,\mathbb E G^{p-1}\). Iteration gives (1). Use moment order at least \(\log(2n)\) for the operator norm.

\subsection{The local scale at a soft wall}\label{the-local-scale-at-a-soft-wall}

Suppose in the same setting that

\[     V(y)=V_0(y)+R\log(1+\exp(A a^\top y+b)),\qquad
       V_0\ \text{convex},\quad |a|=1,\quad A,R>0.\]

This includes a two-choice log sum with an arbitrary positive quadratic and affine terms. Take \(u=A a^\top T+b\), \(w=(1+e^{-u})^{-1}\), \(h=a^\top G a\) and

\[ s=2\max(1,1/R)+\log(2\cosh(u/2)),\quad z=Ah/s.\]

For every integer \(p\ge2\),

\[     \mathbb E z^p/s\le (C\sqrt p)^p.                          \tag{4}\]

In particular for \(R\ge1\),

\[ \left\|\sqrt{w(1-w)}\,|\nabla u|\right\|_{2p}
 \le C\sqrt{A\sigma}\,(p+\log(2n))^{1/2}p^{1/4}.              \tag{5}\]

The squared length on the left before taking norms is four times the squared Hilbert-Schmidt derivative of the vector \((\sqrt w,\sqrt{1-w})\). Thus even at a steep transition the usual slope bound can lose a square root. For \(0<R<1\) the same proof costs an additional factor \(C R^{-(1+1/p)/2}\) in (5).

From (3) and \(\Gamma(h)\le h\,a^\top\mathcal C a\) we obtain

\[       L\log h\ge R A^2 w(1-w)h-1/h.\]

Indeed \(\nabla h=(D_a G)a\) and the squared operator norm of \(G^{-1/2}(D_aG)G^{-1/2}\) is bounded by its squared Hilbert-Schmidt norm. Also \(L T=-x\) by the divergence formula, so \(Lu=-A a^\top x\) and \(\Gamma(u)=A^2 h\). Writing primes for derivatives in \(u\), we have \(s'=w-1/2\), \(s''=w(1-w)\) and \((s')^2+s''=1/4\). Thus

\[ \begin{aligned}
 L\log z
 &\ge A^2 h\left((R-1/s)s''+(s')^2/s^2\right)
                   -A|a^\top x|/(2s)-1/h\\
 &\ge (A/s)\left(z/4-|a^\top x|/2-1/z\right),
 \end{aligned}\]

since \(Rs\ge2\) and \(s\ge2\). Integrate against \(z^{p-1}\). The left integral is nonpositive by integration by parts. The same cutoffs as in (3) apply because \(z\) is bounded for a fixed instance and \(\log z\) has square integrable gradient. Hence with \(d\nu=d\gamma/s\),

\[ \int z^p\,d\nu\le 2\int z^{p-1}|a^\top x|\,d\nu
                       +4\int z^{p-2}\,d\nu.\]

Holder and the Gaussian moment bound give (4). Finally \(|\nabla u|^2\le A^2\|G\|_{\rm op}h\). For \(R\ge1\), \(s^{1+1/p}w(1-w)\) is bounded absolutely. Apply (4) at \(2p\) and (1) to get (5). For smaller \(R\) use the bound \(O(R^{-1-1/(2p)})\) on \(s^{1+1/(2p)}w(1-w)\).

\subsection{Controlling all labels by subtracting one tangent}\label{controlling-all-labels-by-subtracting-one-tangent}

Keep the smoothness and curvature assumptions. Let

\[ V=V_0+R F,\quad F(y)=\log\sum_{i=1}^m\exp(l_i(y))\]

with convex \(V_0\), affine \(l_i\) of slopes of length at most \(W\ge1\) and \(R\ge2\). Write \(\pi_i=\exp(l_i-F)\), evaluated at \(T\) when taking Gaussian moments. Use the unique mode \(y_*\) and subtract the affine tangent \(F_*\) of \(F\) there. Set

\[ \psi=F-F_*,\quad u_i=l_i-F_*,\quad \nabla_y u_i=A_i a_i,
                 \quad |a_i|=1,\quad 0\le A_i\le 2W.\]

Then (4) holds with \(u_i(T)\) in place of \(u\) and \(s_i=2+\log(2\cosh(u_i(T)/2))\), with right side replaced by

\[      \left(C\sqrt p+C W\sigma(p+\log(2n))\sqrt{(n+p)/R}\right)^p .
                                                                    \tag{6}\]

The assertion is uniform over biases and applies even to labels whose probabilities at the mode are exponentially small.

\subsection{Why the affine subtraction works}\label{why-the-affine-subtraction-works}

Write \(v_i=\nabla_y u_i\) and \(\bar v=\sum_i\pi_i v_i\). Since \(\sum_i\pi_i(y_*)v_i=0\), the relative entropy of \(\pi(y_*)\) against \(\pi(y)\) equals \(\psi(y)\). Consequently \(|\bar v|^2\le C W^2\psi\) by Pinsker. By convexity of \(V_0\), \(R\psi\le V-V(y_*)\). Also

\[     \mathbb E_\mu e^{(V-V(y_*))/2}\le 2^n,
     \quad \|\psi(T)\|_p\le C(n+p)/R .\]

For the first estimate compare the integrand to the density at \((y+y_*)/2\) and change variables. Integrating its tail bound starting at \(2n\log 2\) gives the second.

Use only two units of \(R\) and take the \(i\)-th summand in the covariance formula for \(D^2 F\). We get

\[ D^2 V\succeq 2\pi_i(v_i-\bar v)(v_i-\bar v)^\top
       \succeq s_i'' v_i v_i^\top - C W^2\psi I .\]

Indeed \(2(r-t)^2\ge r^2-2t^2\) and \(\pi_i=\exp(u_i-\psi)\ge s_i''(1-\psi)\), where \(s_i''\) is the second derivative in the scalar argument. This comparison does not require that any one reference label dominate.

Apply the test giving (4) with \(h_i=a_i^\top G a_i\) and \(z_i=A_i h_i/s_i\). If \(A_i=0\) the estimate is immediate. Otherwise the new lower bound on \(L\log z_i\) has an extra negative term \(-CW^2\psi(T)\|G\|_{\rm op}\) since \(|Ga_i|^2\le h_i\|G\|_{\rm op}\). On integrating against \(z_i^{p-1}\) and dividing by \(A_i\), use \(s_i z_i/A_i=h_i\). The extra cost on the right of the moment recurrence is at most

\[       C\int z_i^{p-2} W^2\psi(T)\|G\|_{\rm op}^2\,d\gamma/s_i .\]

Holder with powers \(p/(p-2)\) and \(p/2\), then the bounds on \(\psi\) and \(G\), proves (6).

\subsection{The first derivatives needed by the fit}\label{the-first-derivatives-needed-by-the-fit}

For example let the dimension, label count and \(W\) be bounded by fixed powers of \(N\), with \(\sigma=O(1)\) and \(R\ge c(n+\log(2N))W^2\log^2(2N)\) for fixed \(c>0\). Write \(H=\log(2N)\). For \(2\le p\le C_0H\) and \(r\ge N^{-C_0}\) put \(y_i=\pi_i/(r+\pi_i)\). The following Gaussian \(L^{2p}\) norms are all \(O(\sqrt W H^{5/4})\):

\begin{itemize}
\tightlist
\item
  the Hilbert-Schmidt derivative of \((\sqrt{\pi_i})_i\),
\item
  the gradient of any \(y_i\),
\item
  the Hilbert-Schmidt derivative of \((\sqrt r\,y_i)_i\).
\end{itemize}

All derivatives here are in the Gaussian variable. Constants may depend on the fixed powers and \(C_0\).

To verify these orders set \(q\) to an integer of order \(H\) at least \(4p\) and \(\log(2m)\). By (6),

\[ \left\|\max_i z_i/s_i^{1/q}\right\|_q=O(\sqrt H).\]

Also \(s_i\le C+\psi(T)+\log(1/\pi_i)\), so

\[ \sum_i\pi_i s_i^{1+1/q}\le C(H+\psi(T))^{1+1/q}.\]

Indeed the total probability at \(\log(1/\pi_i)>\log m+t\) is at most \(e^{-t}\). Now \(|\nabla u_i(T)|^2\le 2W\|G\|_{\rm op} s_i z_i\) by the directional estimate. Thus the weighted sum of squared gradients is at most

\[ 2W\|G\|_{\rm op}
 \left(\max_i z_i/s_i^{1/q}\right)
 \left(\sum_i\pi_i s_i^{1+1/q}\right).\]

The three random factors have respective norms \(O(H),O(\sqrt H),O(H)\) in \(L^{4p},L^{4p},L^{2p}\) by (1), the maximum estimate and the excess moment bound. Subtracting the probability-weighted mean of the gradients decreases their weighted sum of squares. Hence

\[ \left\|\sum_i\pi_i|\nabla\log\pi_i|^2\right\|_p=O(W H^{5/2})\]

by Holder, (1) and the moment bound on \(\psi\). This proves the first assertion. For the last use \(r y_i^2\le\pi_i\) and \(\nabla y_i=y_i(1-y_i)\nabla\log\pi_i\). For an individual gradient use \(y_i\le\min(1,N^{C_0}\pi_i)\), so \(y_i^2 s_i^{1+1/q}\le C(H+\psi(T))^{1+1/q}\). The subtracted mean has squared norm at most the weighted sum of squared gradients before subtraction. This gives the middle assertion.

For \(N^{-C_0}\le r\le1\) the same first derivative bound holds for the extra scalar test

\[                 \sqrt{\log(1+r/\pi_i)-r/(\pi_i+r)}\]

provided \(\|\log\pi_i\|_2\) is polynomial in \(N\), as for polynomial data magnitudes, inverse curvature floor and mode norm. Indeed set \(t=\log(r/\pi_i)\), \(v=(1+e^{-t})^{-1}\). The radicand \(-\log(1-v)-v\) has derivative \(v^2\) in \(t\) and is at least \(c v^2(1+t_+)\) by the power series for the logarithm and the linear lower bound \(t-1\) for \(t\ge2\). Thus the squared derivative of the square root in \(t\) is at most \(C/(1+t_+)\). Replace the estimate on \(y_i^2 s_i^{1+1/q}\) above by

\[          \frac{s_i^{1+1/q}}{1+t_+}
          \le C(H+\psi(T))^{1+1/q}
                    + C(1+|\log\pi_i|)^{1/q}.\]

The last term has bounded \(2p\) norm by the choice of \(q\) and the polynomial moment hypothesis. The same Holder estimate gives the assertion.

\subsection{A third derivative estimate}\label{a-third-derivative-estimate}

Use the hypotheses of the first derivative estimates for flat choices. Assume also that \(V_0\) is quadratic, and that \(K\), \(1/\kappa\) and \(R\) are polynomially bounded in \(N\). At each point use the metric \(G\) in all three arguments of \(D^3\phi\). In other words, write

\[        S=D^3\phi[G^{-1/2},G^{-1/2},G^{-1/2}],
        \quad C_{ij}=\sum_{a,b} S_{iab}S_{jab}.\]

For \(1\le p\le C_0 H\) the estimate is

\[          \big\|\,\|C\|_{\rm op}\,\big\|_p\le C' W H^{3/2}.
                                                                  \tag{7}\]

In particular, with one unit metric direction fixed, the remaining two slots have Hilbert-Schmidt norm of order \(\sqrt W H^{3/4}\) in these moments, uniformly over the choice of direction, even a point-dependent one.

The differential inequality is the Calabi estimate of \href{https://arxiv.org/pdf/1604.04165\#page=14}{Klartag and Kolesnikov, proof of Proposition 6.1}. We retain the term involving the pulled-back target Hessian before bounding the largest eigenvalue. Here are details in an affine frame to specify this use of the estimate.

At a point make a linear change of variables normalizing \(G\) to \(I\), changing the target coordinates by the inverse transpose to preserve the gradient relation. Write \(B\) for the constant source Hessian, \(D\) for the target Hessian at \(T\) and \(E\) for the target third derivative, all in these coordinates. Thus at the point \(B=G_{\rm old}^{-1}\) and \(D=G_{\rm old}^{1/2}D^2V(T)G_{\rm old}^{1/2}\). In this chart let \(\mathcal L\) be the transported metric operator \(L\), with the new source density in its divergence. Spectral traces of \(C\) are unchanged by the normalization because any two orthonormal frames for the metric differ by an orthogonal map. Write \(A_i=S_{i\cdot\cdot}\) at the point. In this chart \(P=G^{-1/2}\) satisfies

\[ \partial_i P=-A_i/2,\qquad
 \mathcal L P=-\tfrac12(D+C-B)+\tfrac34 C\]

by expansion at identity, (3) with \(B\) in place of \(I\), and \(\sum_i A_i^2=C\). Applying the product rule gives

\[ (\mathcal L S)_{ijk}
 =E_{ijk}-\tfrac12\operatorname{tr}(A_i A_j A_k)
       +\sum_{\rm slots}
              S\big[\tfrac12(B+D)+\tfrac14 C\big]_{ijk}.\]

The last notation means acting by the displayed matrix in one slot and summing over all three slots. Indeed the third derivative of the log determinant yields in \(\mathcal L D^3\phi\) the three terms \(\operatorname{tr}(A_i\partial_{jk}G)\) and its permutations, and \(-2\operatorname{tr}(A_i A_j A_k)\). The former cancel the three cross derivatives with \(P\). Each pair of differentiated frames contributes half the triple trace by symmetry. The chain rule on \(V\) supplies \(E\) and \(D\) acting in each slot.

Let \(e\) be a unit eigenvector of \(C\) at the point with eigenvalue \(\lambda\), and \(A=S_{e\cdot\cdot}\), \(E_e=E_{e\cdot\cdot}\). The preceding formula yields

\[ (\mathcal L C)_{ee}\ge
     \lambda (B+D)_{ee}+\lambda^2/2
          -\operatorname{tr}((B+D)^{-1}E_e^2).\]

Indeed the squared first derivatives of \(S\) contribute nonnegatively. The negative contraction of the triple trace has magnitude at most \(\operatorname{tr}(C A^2)\) since \(\sum_{ij}A_{ij}\operatorname{tr}(A A_i A_j)
=\sum_k\operatorname{tr}(A A_k A A_k)\) by symmetry. This is absorbed by the two internal \(C\) terms. Use \(2|\operatorname{tr}(A E_e)|\le
\operatorname{tr}((B+D)A^2)+\operatorname{tr}((B+D)^{-1}E_e^2)\) for the target term.

\subsection{Absorb the curvature of a concentrated choice}\label{absorb-the-curvature-of-a-concentrated-choice}

In original notation put \(r_i=G^{1/2}(v_i-\bar v)\), where \(v_i\) are the slopes after subtracting the tangent. Then \(D\succeq R\sum_i\pi_i r_i r_i^\top\) and \(E_e=R\sum_i\pi_i(r_i^\top e)r_i r_i^\top\) by the derivative of the categorical covariance. Thus

\[ \operatorname{tr}((B+D)^{-1}E_e^2)
 \le R\sum_i\pi_i(r_i^\top e)^2|r_i|^2
 \le U D_{ee}+1,\qquad
 U=\max_{\pi_i\ge N^{-a}}|r_i|^2 .\]

For the first inequality the matrix with columns \((B+D)^{-1/2}\sqrt{R\pi_i}r_i\) is a contraction. For the second take \(a\) large enough to absorb all other terms by the polynomial bounds on \(m,R,W\) and \(\|G\|_{\rm op}\). For \(q\) of order \(H\), chosen at least \(\log(2m)\),

\[                    \|U\|_q\le C W H^{3/2}.\]

Indeed \(|G^{1/2}v_i|^2=A_i s_i z_i\), with \(s_i\le C+a\log N+\psi(T)\) on the indicated labels. Use (6) at \(2q\) and the maximum bound as in the flat estimate. The mean correction costs at most \(C W^2\psi(T)\|G\|_{\rm op}\) by Pinsker and satisfies the same bound by the assumed size of \(R\).

A cutoff justifies integration without a growth hypothesis on third derivatives. Put \(f=\operatorname{tr}C\). Sum the pointwise inequality over the eigenbasis and use \(\operatorname{tr}C^2\ge f^2/n\). The error is bounded by a constant \(J\) for this instance by uniform ellipticity and bounded target third derivatives. Hence

\[                   Lf\ge f^2/(2n)-J .\]

In source coordinates let \(\chi\) be the square of a fixed smooth bump equal to one on the unit ball, supported inside twice that ball and rescaled to radius \(a\ge1\). At a positive maximum of \(\chi f\), the product rule and \(\nabla f=-f\nabla\chi/\chi\) give

\[      (\chi f)^2/(2n)\le J+(|L\chi|+2\Gamma(\chi)/\chi)\chi f .\]

The coefficient is bounded independently of \(a\) since \(G^{-1}\) is bounded and \(\nabla V(T)\) grows at most linearly. The square in the cutoff cancels its denominator. Letting \(a\) increase gives a global ceiling, polynomial in the chart bounds when those are polynomial. Indeed for the target mode \(y_*\), \(\nabla V(y_*)=0\) and \(|T(0)-y_*|\le\sqrt n\sup\|G\|+\sqrt{n/\kappa}\). The first term controls displacement from the mean by Lipschitz continuity. The second controls the distance of the mean from the mode by integrating the divergence of displacement from the mode. For the integral inequality below one may multiply by the same cutoff and move \(L\) to it by symmetry. The resulting integral vanishes in the limit by the ceiling and the Gaussian tail.

For any integer \(j\ge2\), the chain rule gives \(\mathcal L\operatorname{tr} C^j\ge
j\operatorname{tr}(C^{j-1}\mathcal L C)\) by convexity on positive semidefinite matrices. In each eigenvector direction \(\lambda D_{ee}-U D_{ee}\) is nonnegative for \(\lambda\ge U\). On the remaining directions multiplying by \(\lambda^{j-1}\) costs at most \(U^j\|D\|_{\rm op}\). Integrate in the original coordinates to obtain

\[ \tfrac12\mathbb E\operatorname{tr} C^{j+1}\le
     \mathbb E\operatorname{tr} C^{j-1}
           + n\sup\|D\|_{\rm op}\,\mathbb E U^j .\]

Indeed transfer \(L\) on the scalar trace to a cutoff tending to one. Its image under \(L\) is bounded and supported on escaping annuli by the linear growth of \(\nabla V(T)\). The fixed-instance bound permits dominated convergence. Absorb the first term using \(x^{j-1}\le x^{j+1}/4+2^{j-1}\) for \(x\ge0\). Choose \(j\asymp H\) with \(j\ge p,\log(2m)\). The polynomial factor \(n\sup\|D\|_{\rm op}\) then costs only a constant after taking roots. This proves (7).

\section{The differentiated equation}\label{sec:7}

At order four the target Hessian connects two third derivatives. Taking the norm of the Hessian directly loses the scale of Section \ref{sec:6}. Instead we leave a square root attached to each third derivative. Section \ref{sec:8} will integrate these two factors in time. First we identify precisely which contractions that argument must pay for.

Use the flat hypotheses of the third derivative calculation in Section \ref{sec:6}, with \(\sigma=O(1)\), \(N\) dominating the dimension \(n\), number of labels, data magnitudes and ellipticity bounds up to fixed powers. Write \(H=\log(2N)\), \(l=\lceil H\rceil\), \(W\ge1\) for the affine slope bound and assume \(R\ge\max(2,c(n+H) W^2 H^2)\) for fixed \(c>0\). Let \(T=\nabla\phi\) transport standard Gaussian to the target with negative log density \(V\) and \(G=DT\). Use

\[ S_j=D^j\phi[G^{-1/2},\ldots,G^{-1/2}],\qquad
 b_j=A^{j-2}F^{j-3}j!,\quad T_j=S_j/b_j,\quad 3\le j\le l+2 .\]

Here \(A\ge1\) will be \(\sqrt W\) times a fixed power of \(H\) or a larger crude bound. We use \(F\) a sufficiently large fixed power of \(H\) throughout. Work for sufficiently large \(N\). The norm of a tensor below is the \textbf{largest} operator norm over its divisions into a nonempty input and a nonempty output, using Hilbert tensor products. In particular the norm with one input takes the full square sum on all remaining indices.

Use the affine frame of the third derivative calculation in Section \ref{sec:6}, making \(G=I\) at the point of computation. Write \(B,D\) for the source and target Hessians in this frame, \(C\) for the Gram matrix of \(S_3\) with one input and

\[             P=(B+D)/2+C/4 .\]

All three matrices have operator norm \(N^{O(1)}\) everywhere. For \(C\) use the crude uniform bound at the end of the third derivative calculation, whose right hand tensor has polynomial bound by ellipticity and the derivatives of \(V\). Let \(\mathcal L\) be the metric operator in this frame. It contracts first derivatives by the ordinary Euclidean metric in the product rule at this point.

\subsection{A property of the target}\label{a-property-of-the-target}

Write \(E_r\) for the target derivative \(D^r V\) in the frame. For \(2\le r\le l+2\), on any division into inputs and outputs, choose one input and one output. We require

\[ \|E_r\text{ with }P^{-1/2}\text{ on both chosen indices}\|
                   _{\rm given\ division}
               \le (C_1 r)^{C_1 r} A^{r-2}.                    \tag{1}\]

At \(r=2\) this follows from \(D\preceq2P\). Globally (1) holds for \(A=N^{C_2}\) large enough, by the polynomial bounds on metric slopes and the argument below. It also holds with \(A=\sqrt W H^{C_3}\) except on Gaussian probability at most \(\exp(-H^8)\), increasing \(C_3\) if necessary.

Indeed let \(r_i=G^{1/2}(v_i-\bar v)\) be the centered slope in Section \ref{sec:6}, with \(v_i=A_i a_i\) and \(\bar v=\sum_i\pi_i v_i\). The law on labels has probabilities \(\pi_i\) at \(T\). Then \(R\sum_i\pi_i r_i r_i^\top\preceq D\). For \(r\ge3\), \(E_r\) is \(R\) times the order-\(r\) cumulant of this law. Expand in partitions, taking independent draws across parts and one common draw within each part. The sum of absolute coefficients is at most \(r!2^r\) by ordering parts. When \(|r_i|\le A\) on every contributing draw, fix unit input and output tensors. Contract each first with its marked vector \(P^{-1/2}r_i\). Its expected squared remaining norm is at most \(2/R\). Apply Cauchy-Schwarz across the two sides and use \(A\) on all other legs. This also works with indicators restricting the draws, since their presence can only decrease the two squared estimates.

For the improved bound discard in this calculation the draws with \(\pi_i<\exp(-C_4 H^2)\). The total cost is at most one for \(C_4\) sufficiently large. Indeed all metric vectors, inverse square roots and \(R\) have polynomial size, so the absolute bound including the partition count is \(\exp O(H^2)\) before paying the exceptional probability for one of \(O(H)\) draws. On the retained labels

\[ |r_i|^2\le C W s_i z_i+C W^2\psi(T)\|G\|_{\rm op},
          \quad s_i\le C(1+H^2+\psi(T))\]

by the flat estimate. For \(q=\lceil H^9\rceil\), Section \ref{sec:6}, (6) bounds \(\|\max_i z_i/s_i^{1/(2q)}\|_{2q}\) by \(H^{O(1)}\). This uses only \(W\sigma\sqrt{(n+2q)/R}\le H^{O(1)}\). The excess \(\psi(T)\) has \(p\)-norm \(O((n+p)/R)\) and the matrix norm of \(G\) has \(p\)-norm \(O(p+\log(2n))\) for every \(p\ge2\). Thus the maximum retained squared length has \(q\)-norm \(W H^{O(1)}\) by Holder. Markov proves the claim. Likewise \(\|T_3\|\le1\) outside probability \(\exp(-H^8)\). In the last trace recurrence of the third derivative calculation in Section \ref{sec:6} use \(j=q\), with exactly this bound on the largest retained squared length and the same crude bound on discarded terms. Taking the \(q\)-th root absorbs the polynomial factor and gives \(\|\|S_3\|^2\|_q\le W H^{O(1)}\). For order three the two possible matrix shapes are transposes.

\subsection{Differentiate in the moving frame}\label{differentiate-in-the-moving-frame}

Fix an order \(4\le k\le l+2\). At the point suppose that (1) holds and \(\|T_j\|\le1\) for \(3\le j<k\). Put \(U=\|T_k\|\). For \(3\le j\le k\) we have

\[     \mathcal L T_j=
      \sum_{\rm slots}P\cdot T_j+\mathcal E_j+\mathcal V_j .  \tag{2}\]

Here the first term acts by \(P\) on each slot, summed once. The following bounds use a fixed exponent \(c_1\) independent of \(k\). Put \(M=H^{c_1}\), increasing the exponent to cover fixed polynomial factors. Then

\[     \|\mathcal E_j\|\le M A^2 F(1+U)^2.                       \tag{3}\]

The target terms \(\mathcal V_j\) will be specified separately. For \(j<k\) the first derivative has, with its extra index placed on either side of any division of the original slots,

\[ \nabla T_j=\frac{b_{j+1}}{b_j}T_{j+1}+\mathcal R_j,\quad
 b_{j+1}/b_j=(j+1)AF,\quad \|\mathcal R_j\|\le M A.           \tag{4}\]

Indeed the frame derivative is \(-S_3/2\) at the point, with one slot for the derivative. The resulting two tensor contraction is a composition of maps tensored with identities. Orient the common edge so both factors have inputs and outputs. If all external indices of one factor are on one side, its common edge must point toward the other side.

Here are details for (2). Differentiate the log determinant equation \(j\) times in fixed coordinates. The trace with a single differentiated matrix and the first target derivative give \(\mathcal L D^j\phi\). The terms with two differentiated matrices and one singleton derivative group are \(\sum_{\rm slots}\operatorname{tr}((\partial_iG)
(\partial_{\rm rest}G))\). They cancel exactly against the cross derivatives between the tensor and the corresponding frame. This follows by symmetry, since the frame derivative is \(-\partial_iG/2\) and the product rule doubles each pair. The target Hessian terms with one singleton group give \(D\) acting in every slot. The operator applied to an individual frame contributes \((B-D)/2+C/4\), giving the first term of (2).

The remaining log determinant terms are cycles of tensors \(S_{m_1+2},\ldots,S_{m_r+2}\), \(m_i\ge1\), \(\sum_i m_i=j\), \(r\ge2\), excluding \((1,j-1)\) and its reverse. Each tensor has \(m_i\) external legs and two legs contracted with its neighbors. The cross derivatives between pairs of frames give the same cycle shape with sizes \(1,1,j-2\), with coefficient \(1/2\) per pair. In every division of the external legs choose a vertex bearing an input and a different vertex bearing an output. Such a pair exists because every vertex has an external leg. Direct the two arcs from the former to the latter. Every vertex now has an input and an output. Apply these maps in acyclic order with identity on unused indices, even for a two-vertex cycle with parallel edges. The norm costs at most the product of the indicated tensor norms.

For ordered group sizes the total coefficient magnitude in the log determinant expansion is at most \(j!/\prod_i m_i!\) by expanding the trace of the logarithm in powers of the perturbation. Thus after normalizing and including the \(b\) factors the charge per composition is at most

\[             A^2 F^{3-r}(j+2)^{2r}(1+U)^2 .\]

There can be at most two occurrences of order \(k\) since \(2(k-2)\ge k\). There are at most \(j^{r-1}\) compositions of this length. The pair-of-frame terms obey the same bound with a polynomial factor. Summing proves (3).

\subsection{Two marked legs, even in a mixed division}\label{two-marked-legs-even-in-a-mixed-division}

The smallest example has order four. Two copies of \(S_3\) are joined by the target Hessian \(D\). Give each copy one external input and one external output. Orient the connecting path from the first copy to the second. Each copy still has a free leg on the other side of the pairing.

\[ \begin{array}{ccccc}
 &\text{output}&&\text{output}&\\
 &\uparrow&&\uparrow&\\
 &S_3&\xrightarrow{\quad D\quad}& S_3&\\
 &\uparrow&&\uparrow&\\
 &\text{input}&&\text{input}&
 \end{array}
 \qquad
 D=P^{1/2}\underbrace{(P^{-1/2}DP^{-1/2})}_{\text{norm at most }2}P^{1/2}.\]

Read the left copy forward from the inputs and the right copy backward from the outputs. Each acquires one \(P^{1/2}\) on its connecting leg. The middle costs at most two by \(D\preceq2P\). We have traded a possibly large pointwise norm of \(D\) for two weighted outputs. The time integral in (6) of Section \ref{sec:8} controls exactly this kind of output. For higher orders we must still find two distinct places to attach the weights.

Each target term in \(\mathcal V_j\) consists of \(E_r\) with children of sizes \(m_1,\ldots,m_r\) summing to \(j\), \(r\ge2\), excluding \((1,j-1)\) and its reverse. A child is \(S_{m_i+1}\) with \(m_i\) external legs, interpreting \(S_2\) as identity. All nonsingleton children have order at most \(j-1\). Divide the external legs into inputs and outputs. Select a child with at least one input and a distinct child with at least one output. Mark those two connections. Direct the first toward \(E_r\), the second away from it. Direct each other edge so its child has both inputs and outputs. This is possible as above.

Use input and output tensors \(x,y\) in the bilinear pairing, allowing spectator legs matching the two sides by identity. On \(x\) act first by the normalized input child \(T_{m_i+1}\) on \textbf{all} its input legs, carrying all other legs by identity. Among its outputs keep the marked connection, applying \(P^{1/2}\) there. A singleton just applies \(P^{1/2}\) on the selected original index. On \(y\) use the analogous operation in reverse at the other marked connection. Then the pairing is bounded by the product of the two resulting norms times the coefficient below. Indeed between those two operations there is an acyclic composition of the unmarked normalized factors, permutations, identities and the matrix in (1). The output legs of the first child that already meet \(y\) just pass through. The same holds for the input legs of the second child that meet \(x\).

Let \(u\) be the number of nonsingleton children. Multiplying the norm bound (1) by the \(b\) factors and by the number of assignments to each ordered composition gives at most

\[ (C_1 r)^{C_1r}\frac{j!}{\prod m_i!}
     \frac{A^{r-2}\prod_{m_i>1} b_{m_i+1}}{b_j}
 \le M^r F^{3-r-u}.                                          \tag{5}\]

There are at most \(j^{r-1}\) compositions. Thus after taking the largest product of the relevant two norms, the total coefficient costs at most \(M\) when \(j=3\), where both marked children are singletons. For every \(j\ge4\) it costs at most \(M/F\), since \(r+u\ge4\). The two-child term at order four uses \(D\) on two copies of \(S_3\). The estimate has kept the corresponding weighted outputs on both copies.

\section{Controlling the two marked indices over time}\label{sec:8}

We need one estimate up to logarithmic order. Write \(l=\lceil\log(2N)\rceil\). Define \(B_j\) to be the largest Euclidean norm of the tensor left after fixing one index of \(S_j\) to a unit vector. For an absolute \(c\) the goal is

\[     \left\|\max_{3\le j\le l+2} B_j^{1/(j-2)}\right\|_{8l}
                     \le \sqrt W\, H^c .                       \tag{A}\]

To see the role of time, take a fixed symmetric matrix \(K\succeq0\) and let \(x'(t)=-Kx(t)\). Then

\[        2\int_0^b |K^{1/2}x(t)|^2\,dt=|x(0)|^2-|x(b)|^2.\]

A large weight makes the motion decay faster. Thus a time integral can control the weighted output without a bound on the largest eigenvalue. We need this saving on both marked connections, along a random path.

Here the matrix \(P\) of Section \ref{sec:7} becomes \(K\) in the moving frame. The new notation \(P(t,s)\) denotes propagation from time \(s\) to \(t\). We use the unscaled \(S_j\) and call the size allowance \(d_j\) in place of \(b_j\). Estimate (6) below is the weighted part of the argument.

The auxiliary estimate below concerns a dissipative linear evolution. Its dual form will allow us to estimate a derivative from a terminal value and a forcing term, even when the latter contains the derivative itself.

\subsection{Using a forward estimate on a backward equation}\label{using-a-forward-estimate-on-a-backward-equation}

We need to test inputs changing in response to the same random path which determines the measurements.

On \([0,b]\) take an adapted continuous symmetric positive semidefinite matrix \(K_t\). Write \(P(t,s)\) for the pathwise evolution from \(s\) to \(t\) of \(\dot x=-K_t x\). This is a contraction. Write \(\mathbb E_s\) for conditional expectation up to \(s\). Let \(J_t\) be an adapted measurable matrix process with

\[ \mathbb E_s\int_s^b |J_tP(t,s)x|^2dt\le |x|^2,\qquad
 b\sup_t\|J_t\|^2\le 2^m\]

for an integer \(m\ge1\) and every input measurable at \(s\). In the first condition it suffices to test deterministic vectors by the matrix inequality. Use the norm of \(L^2\) over time and probability for processes. Suppose

\[ Z_t=\mathbb E_t\left[P(b,t)^*f-
               \int_t^b P(v,t)^*J_v^*u_v\,dv\right].            \tag{1}\]

Then for square integrable terminal data and adapted forcing,

\[ \|JZ\|_2\le(m+2)\|f\|_2+C(m+2)^2\|u\|_2 .                    \tag{2}\]

The estimate holds conditionally at the start of a subinterval with the same \(m\). There is no dimension factor.

\textbf{Terminal part.} Here \(Z_s=\mathbb E_s P(t,s)^* Z_t\) and

\[ \mathbb E|Z_t-P(t,s)Z_s|^2
     \le\mathbb E|Z_t|^2-\mathbb E|Z_s|^2.\]

Expand the square and use contraction. Decompose \(Z_t\) into the propagated initial value, the propagated increments at the left endpoints of the successive dyadic intervals containing \(t\), and the final difference inside its depth \(m\) cell. At each level only the right half of each parent receives an increment. For a parent starting at \(s\) with midpoint \(v\) the increment is \(Z_v-P(v,s)Z_s\), propagated from \(v\). The evolution property gives the exact sum. At one level the squared norms of these increments sum in expectation to at most \(\mathbb E|f|^2\) by the preceding inequality on disjoint intervals. The observation bound controls the time integral after applying \(J\). The last cell difference costs at most \(\mathbb E|f|^2\) in squared norm after applying \(J\), by the second assumption times cell length and the sum of increases in second moment over all cells. Use the triangle inequality over levels.

\textbf{Forcing.} Split pairs \(t<v\) at the first dyadic split placing \(t\) on the left and \(v\) on the right. At the midpoint \(r\) of a parent ending at \(d\) put \(g=\mathbb E_r\int_r^d P(v,r)^*J_v^*u_v\,dv\). The observation estimate by duality bounds \(\mathbb E|g|^2\) by \(\mathbb E\int_r^d |u_v|^2dv\). For \(t\) in the left half use the terminal estimate with \(g\) at \(r\). Sum the squares within each level and the norms over levels. Pairs inside one final cell cost at most \(\|u\|_2\) by conditional contraction in second norm and the scalar integral kernel of height \(\sup\|J\|^2\) on cells of length \(b2^{-m}\). This proves (2).

\subsection{Consequence for a matrix equation}\label{consequence-for-a-matrix-equation}

Suppose a bounded continuous matrix process \(S\) satisfies

\[ dS=(K_o S+S K_i+F)\,dt+dM\]

with symmetric nonnegative input and output damping and a continuous martingale. Write \(P_i,P_o\) for the two propagators. Suppose

\[      |y^\top F x|\le \sum_\alpha c_\alpha
                    |J_{i,\alpha}x|\,|J_{o,\alpha}y|\]

with nonnegative deterministic coefficients, each observation satisfying both assumptions on its own side. Set \(c=\sum c_\alpha\). This inequality is used only when the summands arise from a sum of matrices, each bounded by its own term. Each then factors through the observations with a middle contraction, by restricting to their ranges and extending by zero. This is measurable by the Moore-Penrose formula.

For deterministic unit \(x\), put \(Z_t=S_tP_i(t,0)x\). The propagator is of finite variation, even with random coefficients. In the drift the two input terms \(S K_i P_i x\) and \(S\dot P_i x=-S K_i P_i x\) cancel exactly, without any commutation or eigenvector assumption. This leaves \(K_o Z+F P_i x\). Each forcing term is an output observation adjoint applied to a process of norm at most \(c_\alpha\). The proof of (2) permits a different observation for the forcing and the one on \(Z\). Consequently for each \(\alpha\)

\[ \|J_{o,\alpha}Z\|_2\le C(m+2)^2(\|Z_b\|_2+c).\]

Taking expectations in the square norm identity for \(Z\) now gives

\[ \left(\mathbb E\int_0^b 2|K_o^{1/2}Z|^2dt+
            \mathbb E\operatorname{tr}[Z]_b\right)^{1/2}
         \le C(m+2)(\|Z_b\|_2+c).                             \tag{3}\]

Indeed the forcing pairing costs at most \(c\) times the largest displayed observation norm. Formula (1) follows from the product rule with \(P_o(t,s)^*\) starting at any \(s\). Testing at time zero against a unit \(y\) also gives

\[ |y^\top S_0x|
 \le\left(\frac1b\mathbb E\int_0^b |Z_t|^2dt\right)^{1/2}+c   \tag{4}\]

for a fixed starting state, by averaging the end time in the product rule and applying both forward bounds.

\subsection{A diffusion and a moving frame}\label{a-diffusion-and-a-moving-frame}

Use the diffusion in the source with generator \(L=\operatorname{div}_\gamma(G^{-1}\nabla)\), drift \(-\nabla V(T)\) and diffusion matrix \(\sqrt2\,G^{-1/2}\). It is conservative with invariant law \(\gamma\). Indeed the coefficients are smooth with at most linear growth, the diffusion matrix bounded and uniformly elliptic for each instance, and the divergence identity gives the stationary forward equation. Equivalently apply uniqueness for Lipschitz coefficients using the global third derivative bound. All polynomial moments are finite on finite intervals from each fixed start.

Use the horizontal frame \(E\) of the Hessian metric along this path. Explicitly use the Stratonovich equation \(dE=-\tfrac12 G^{-1}(\circ dG)E\), so \(E^\top G E=I\). At any point in fixed linear coordinates with current \(G=E=I\) the noise derivative in coordinate \(i\) is \(-A_i/2\) for \(A_i=\partial_i G\). The drift is \(-LG/2+3\sum_i A_i^2/4\), from the derivative of \(G^{-1}\) and the variation of \(E\) in the Stratonovich product. This agrees through drift and first variation with the frame in the differentiated equation. The path cannot explode by the metric identity. All estimates on conditional expectations below are unchanged by an orthogonal change of initial frame.

The stochastic product rules at any fixed order are justified even before obtaining uniform estimates. For a fixed instance all derivatives have at most polynomial growth, with no uniform degree required here. Indeed the Hessian of \(\phi\) is bounded with bounded derivative by the crude third derivative estimate. On balls of radius one the coefficients of \(\operatorname{tr}(G^{-1}D^2\partial_i\phi)
=\partial_i[V(T)-|x|^2/2]\) have uniformly bounded Holder norms of exponent \(1/2\). Its right side has such norm of polynomial growth in the center. Interior Schauder estimates and successive differentiation give the assertion on successively smaller balls. The derivatives of \(V\) from order two up are bounded for each fixed order and instance. Hence stopped product rules pass to expectations by moment bounds, including the square integrability of the martingale terms.

For a collection of slots \(I\) let \(K_I\) be the sum of its actions on each slot. Its damped propagation \(P_I\) is a tensor power of the one-slot propagation. Use the \textbf{unscaled} tensors \(S_j\) in the moving frame. For any division into nonempty input and output sets \(I,O\),

\[   dS_j=(K_O S_j+S_j K_I+F_j)dt+dM_j .                         \tag{5}\]

The residual \(F_j\) consists of the cycles and target terms listed in the differentiated equation. The instantaneous martingale coefficient is \(\sqrt2\,\mathcal D S_j\) up to an orthogonal noise rotation. Here \(\mathcal D S_j\) equals \(S_{j+1}\) with one new index plus the \(j\) terms acting on a slot by \(-S_3/2\) with that new index. These are just the frame product rules above. For (5) one only uses the unscaled identities, without any hypothesis on the sizes of \(S_j\).

\subsection{Two estimates in the induction}\label{two-estimates-in-the-induction}

A pointwise bound lets us pass through an unmarked factor. For each of the two marked factors we instead need a square integral in time, so that Cauchy-Schwarz controls their product. This is why the induction carries two estimates even though the final approximation only asks for derivatives.

Put \(b=A^{-2}\), with \(A\ge 1\) from the target bound (1) in Section \ref{sec:7}, enlarged to bound \(\|S_3\|\) too. Use either a global crude \(A=N^{C_0}\) or the good-set choice \(A=\sqrt W H^{C_1}\). Constants below are independent of the order \(j\le \lceil H\rceil+2\). Fix a sufficiently large logarithmic factor \(R_0=H^{C_2}\) and then \(F=H^{C_3}\) with much larger exponent. Use budgets

\[       d_j=j! A^{j-2} F^{j-3}\quad(j\ge3).\]

For each division we bound the operator norm at the starting point by \(d_j\) and also bound the following energy norm by \(R_0 d_j\). For a unit tensor \(x\) on \(I\) take the square root of

\[ \mathbb E_0\int_0^b
 \left(|K_O^{1/2}S_jP_I(t,0)x|^2+
       |(\mathcal D S_j)P_I(t,0)x|^2\right)dt .                \tag{6}\]

The derivative index is left as an extra output. Each separate output slot weighted by \(K^{1/2}\) is controlled by the first summand. The bounds tensor with arbitrary idle input indices, by summing the squared estimates in an orthonormal basis. Additional forward propagation on the idle indices only contracts. This is important for inputs entangled across several factors.

First reason with global bounds. We describe localization below. The following numbers bound forward observation norms, meaning the square root of the time integral in the hypothesis of (2) with a unit starting vector. They work on any shorter interval by positivity, from any current point by the Markov property.

\begin{itemize}
\tightlist
\item
  A single marked leg with \(K^{1/2}\) costs at most one by differentiating the squared length under damping. A marked leg on an output of \(S_v\) costs at most \(R_0d_v\) for \(v<j\) by (6).
\item
  An unweighted \(S_v\) with at least two output legs costs at most \(H^{C_4}d_{v-1}\) for \(4\le v\le j\), \textbf{including} the unknown top tensor. Indeed take one of those outputs as the derivative index in (6) at order \(v-1\). The frame corrections cost at most \(v A d_{v-1}\sqrt b/2\) by the two-factor orientation in the differentiated equation. Take \(C_4>C_2+2\). For \(S_3\) the corresponding cost is at most \(A\sqrt b=1\).
\end{itemize}

\subsection{Bound the drift without using the unknown top norm}\label{bound-the-drift-without-using-the-unknown-top-norm}

For every term bound its bilinear form by two observations as in (3). The sum \(c\) of their charges, after normalizing each observation, is at most \(H^{O(1)}A\) for \(j=3\), and at most \(d_j/H^{10}\) for \(j\ge4\) by choosing \(F\) large. Here are the counts.

\textbf{Cycles.} For \(r\) vertices with exterior sizes \(m_i\) choose two distinct vertices as source and sink bearing input and output respectively. If any \(m_i\ge2\), include a largest vertex in this pair. This is possible by choosing its role according to an opposite leg elsewhere. For \(r=2\) both sizes are at least two due to the cancellation of singleton groups. Orient both arcs from source to sink. The source has two outgoing cycle legs and the sink has two in reverse. Use the unweighted observations there, with identities on unused legs of the original input and output. Between them bound all other vertices by the inductive pointwise norms. They have strictly smaller order, since an order \(j\) vertex requires \(m_i=j-2\) and is selected (both are selected if tied at order four). This factors the bilinear form by acyclic composition.

For a fixed ordered size list the coefficient is at most \(j!/\prod m_i!\), up to a polynomial in \(j\) covering frame terms. The unmarked factors cost \(d_{m_i+2}\), the two marked ones cost \(H^{C_4}d_{m_i+1}\) for \(m_i\ge2\), or one for \(m_i=1\). After dividing by \(d_j\) the powers of \(A\) cancel and the remaining bound including all choices of sizes at length \(r\) is

\[             H^{C_5 r} F^{3-r-s},\]

where \(s\) counts marks of size at least two, using the worst allowed \(s\). This absorbs factorial ratios and \(j^{r-1}\) compositions. For \(j\ge4\) the exponent is at most \(-1\) at \(r=2,3\) and at most \(3-r\) thereafter.

\textbf{Target terms.} Mark distinct children bearing an input and an output as in the two marked legs argument. Their forward observations include \(K^{1/2}\) on the connection to the target. For a singleton child this costs one. Each nonsingleton child of size \(m_i\) costs at most \(R_0d_{m_i+1}\) if marked and \(d_{m_i+1}\) otherwise. The remaining target operator costs \((C r)^{Cr}A^{r-2}\) by the weighted target estimate. Again all children have smaller order. If \(u\) children are nonsingleton, the analogous bound is \(H^{C_5r} F^{3-r-u}\), since \(\sum_i(m_i-1)=j-r\). For \(r=2\) both children are nonsingleton. For \(r=3,j\ge4\) at least one is. The sums converge with the claimed slack by increasing \(C_3\) after \(C_5\). For \(j=3\) only the triple singleton cases occur, costing \(O(A)\) directly, independently of \(R_0,F\).

\subsection{First a global ceiling}\label{first-a-global-ceiling}

Take the crude \(A\). At order three the pointwise bound is given. For \(j\ge4\) orient any division, transposing if needed, to leave at least two output legs. Formula (4) and the second observation estimate give

\[           \|S_j(0)\|\le A H^{C_4}d_{j-1}+c \le d_j/2.\]

Here (4) uses only forward estimates, so no pointwise bound on the top observation was needed. The averaging uses the martingale coefficient at order \(j-1\) for the terminal observation. The martingale at order \(j\) drops out in expectation. Its full bracket is on the left in (3), so no frame correction at order \(j\) must be absorbed. The product rule for (4) is valid by the polynomial growth argument. Now all observation matrices used at this order have bounded norms globally. Every one, divided by the stated forward bound, is bounded by \(\exp O(H^2)\) since there are at most \(O(H)\) slots and \(K\) is polynomially bounded. Thus one can use \(m=\lceil H^3\rceil\) in (2) for sufficiently large \(N\), irrespective of the fixed logarithmic powers chosen. Apply (3) with terminal norm at most \(d_j\) to prove (6) with budget \(R_0 d_j\). Take, for example, \(C_2=10\), using the direct \(O(A)\) charge at order three. This closes the global induction. In particular all needed tensors, drift terms and normalized observations cost at most \(\exp O(H^2)\) pointwise, even when measured against the smaller budgets in the next argument. This last assertion concerns observations used in the forcing, not the highest martingale derivative in (6).

\subsection{Keep the smaller bounds on a large set}\label{keep-the-smaller-bounds-on-a-large-set}

Now use \(A=\sqrt W H^{C_1}\). Start with a compact set of Gaussian complement at most \(e^{-H^7}\) where the target bound and \(\|S_3\|\le A\) hold. Such a subset exists by the exceptional estimates and inner regularity. At every subsequent restriction of a compact set \(E\), retain starting points \(x\in E\) where

\[ \mathbb E_x\left[\int_0^b {\bf1}_{X_t\notin E}\,dt+
                   {\bf1}_{X_b\notin E}\right]\le e^{-H^4},
                                                               \tag{7}\]

where \(X_t\) denotes the source diffusion. By stationarity and Markov the new exceptional probability is at most \((1+2e^{H^4})\gamma(E^c)\) before compact approximation. Take a compact subset losing at most \(e^{-H^7}\) more. With two restrictions per order the total stays below \(e^{-H^6}\) for large \(H\).

Here is the precise use of restriction. Suppose that on \(E\) the pointwise and energy inductions hold at smaller orders. In the drift retain the ordinary factorization only at times in \(E\). Set both observations of each term to zero outside \(E\). Each restricted observation has the asserted forward bound \textbf{from every starting point}. From \(E\) the first bullet follows by the smaller order energy bound, and the second by that energy bound and the pointwise frame estimate at times in \(E\). From outside \(E\) wait for the first hit of the compact set. Earlier times contribute zero, the incoming propagator is a contraction, and the strong Markov property gives the same bound for the remaining interval. These statements are uniform over initial frames and include any later starting time.

At starts satisfying (7), the omitted drift against a unit propagated input costs at most \(\exp(O(H^2)-H^4/2)\) in process second norm. Include it as an extra forcing with output observation the identity, which has forward norm at most one. Thus in (2)-(4) its process norm simply adds to \(c\). Likewise the integral of the top tensor squared outside \(E\) is negligible by the global bound. Use (4) as before to get the improved pointwise bound on the first restricted set. Apply (7) once more with that set to control the terminal second norm by \(d_j+o(1)\) for (3), using the global bound on its complement. The earlier drift estimate still holds because the second set is contained in the first. For order three use the initial pointwise bound and the same restrictions. This proves both estimates inductively.

Finally take the maximum of \(\|S_j\|^{1/(j-2)}\) over the specified orders. On the retained set it is at most \(A H^{O(1)}\). On the exceptional set use the global estimate and probability \(e^{-H^6}\) even after raising to power \(8\lceil H\rceil\). This proves (A). The proof uses all nonempty divisions of each tensor internally even though the application only asks for a single input leg.

\section{From the derivative estimate to the required degree}\label{sec:9}

On the bounded covariance flat charts of the third derivative estimate use \(H=\log(2N)\) with \(N\) enlarged by a fixed power to bound all polynomial data, including the requested inverse accuracy. Write \(W\ge1\) for the slope bound. For \(j\ge3\) put

\[ S_j=D^j\phi[G^{-1/2},\ldots,G^{-1/2}],\qquad
 B_j=\sup_{|u|=1}\|S_j[u,\cdot,\ldots,\cdot]\|_{\rm HS}.\]

Section \ref{sec:8} proves the following estimate for some fixed \(c\), with \(l=\lceil H\rceil\):

\[ \left\|\max_{3\le j\le l+2} B_j^{1/(j-2)}\right\|_{8l}
                       \le \sqrt W\, H^c .                    \tag{6}\]

Constants and a larger fixed power of \(H\) are harmless. Then degree \(k=W H^{O(1)}\) suffices in Section \ref{sec:5}, (1) with the extra square test and inverse polynomial thresholds. Only one input of each tensor is fixed in (6). Bounding a derivative on repeated copies of a single direction would not give the stated premise.

\subsection{Differentiate products without paying for the dimension each time}\label{differentiate-products-without-paying-for-the-dimension-each-time}

At a fixed Gaussian point let \(M\) be the maximum inside (6), increased to at least \(\sqrt W\). Hold the metric matrix there fixed when taking the following Taylor coefficients. The map \(G^{-1/2}D^rT\) from the Hilbert tensor product of \(r\) Euclidean inputs to one vector has norm at most

\[                      M^{r-1}\|G\|^{r/2}\]

for \(1\le r\le l\). This follows by taking the adjoint and applying \(B_{r+1}\), with \(r=1\) immediate. Matrix norms without a subscript here are operator norms. For \(D^rG\) with \(G^{-1/2}\) on the two matrix indices, the map taking one fixed matrix input to the tensor of the other index and all derivative indices has norm at most \(M^r\|G\|^{r/2}\). This time apply \(B_{r+2}\). Put \(Z=(G+sI)^{-1}\). In a derivative of the inverse, the intermediate contractions are by \(G^{1/2}Z G^{1/2}\) of norm at most one. Each new factor can be applied with identities on all previously emitted derivative indices. The two ends cost \(\|ZG^{1/2}\|^2\le a^{-1}\). Summing over the ordered compositions of \(l\) gives

\[   \|D^l Z\|_{\rm HS}\le
       \sqrt n\,a^{-1} l! 2^l M^l\|G\|^{l/2}.\]

The initial \(\sqrt n\) sums the starting index only once. The estimate for \(T\) follows directly from its map bound and the remaining output factor \(G^{1/2}\).

\subsection{Charge each extreme logit against its scalar derivative}\label{charge-each-extreme-logit-against-its-scalar-derivative}

In the flat estimate use the anchored logits \(u_i\), their slopes \(v_i\), the excess \(\psi\) and \(s_i,z_i\) there. Write \(L_i=-\log\pi_i\ge0\), \(P=1+H+\psi(T)\). There is a random \(Y\ge1\) with \(\|Y\|_{8l}=H^{O(1)}\) such that

\[              |G^{1/2} v_i|\le\sqrt W\,Y\sqrt{P+L_i}\]

simultaneously. Indeed the square on the left is \(A_i s_i z_i\), \(s_i\le C(P+L_i)\), and \(\max_i z_i/s_i^{1/q}\) has \(q\)-norm \(O(\sqrt H)\) for \(q\) a sufficiently large constant times \(l\). The extra maximum of \(s_i^{1/q}\) has bounded \(q\)-norm because the sum of the first moments is polynomial in \(N\) by the data bounds and the mode estimate. Apply Cauchy-Schwarz. Consequently for \(1\le r\le l\),

\[       \|D^r(u_i\circ T)\|_{\rm HS}
           \le (M\sqrt{\|G\|})^r Y\sqrt{P+L_i}.               \tag{7}\]

The same derivatives of \(\log\sum_i\exp(u_i\circ T)\) are bounded by \((C l^2 M\sqrt{\|G\|}Y\sqrt P)^r\). To check this, expand \(\log\sum_i\pi_i\exp(\Delta u_i)\) in the Taylor increments. For each product of \(h\le r\) increments under a single average use \(\sum_i\pi_i(P+L_i)^{h/2}\le(C P)^{h/2}\) by \(\Pr_\pi(L_i>\log p+t)\le e^{-t}\) and \(h\le l\). Tensor products multiply Hilbert-Schmidt norms. The expansions of the exponential and logarithm through degree \(r\) use at most \(4^r\) ordered composition choices with coefficients bounded by one before multiplying by \(r!\). Subtraction from (7) thus gives

\[ \|D^r L_i\|_{\rm HS}
 \le (C l^2 M\sqrt{\|G\|}Y)^r(P+L_i)^{r/2}\]

but for very large \(L_i\) we use the sharper direct sum \((C l^2 M\sqrt{\|G\|}Y)^r(P^{r/2}+\sqrt{P+L_i})\).

For \(\pi_i\) and \(y_{is}\) the outer derivatives of order \(h\ge1\) as functions of \(L_i\) have magnitude at most \(h!C^h\min(1,\exp(C_0 H-L_i))\) by a fixed complex disk, where \(s\ge N^{-C_0}\). Their product with \((1+L_i)^{h/2}\) costs at most \(h!(C\sqrt H)^h\). For the square test use \(t=L_i+\log\eta\) and \(f(t)=\sqrt{\log(1+e^t)-e^t/(1+e^t)}\). On \(t\le 4\) it is analytic on a uniform disk, bounded there, using the analytic factorization \(e^t\) times a nonzero analytic factor near \(-\infty\). On \(t>4\) use radius \(t/4\), writing the radicand as \(z-1+O(e^{-\Re z})\) on that disk. It stays in the right half plane. Thus \(|f^{(h)}(t)|\le h!C^h(1+t_+)^{1/2-h}\). Multiplication by \((1+L_i)^{h/2}\) again costs at most \(h!(C\sqrt H)^h\) since \(|\log\eta|=O(H)\).

In a composition with \(h\) inner derivatives of total order \(l\), their scalar factors are bounded by \(2^l P^{l/2}(1+L_i)^{h/2}\) using the sharper sum. Thus the order \(l\) Hilbert-Schmidt norms after composition are at most

\[             (C l^5 M \sqrt{\|G\|} Y\sqrt P)^l .\]

Use Holder with four factors in \(L^{8l}\), (6), the matrix moment bound and the excess moment bound. For all required tests the order \(l\) derivative has second norm at most \(N^{O(1)}(\sqrt W H^{O(1)})^l\). The moment bounds also justify weak differentiation against Gaussian polynomials by cutoff. Dividing by \(\sqrt{(k)_l}\) gives any fixed inverse polynomial error by increasing the logarithmic power in \(k\). All grid tolerances remain inverse polynomial since \(k\) is bounded by a fixed polynomial in \(N\) for large \(N\). Constants depending on the requested polynomial accuracy can be absorbed in the degree multiplier.

\begin{namedproof}{Lemma}{smooth}{Completion of the proof}

The Hermite tail estimate used here follows by summing squares of the differentiated orthonormal basis. A coefficient of total degree \(j\) contributes its squared norm times the falling factorial \((j)_l\) to the squared \(L^2\) norm of the full order-\(l\) derivative. Every term beyond \(k\) contributes at least \((k)_l\) times its square. With \(l=\lceil H\rceil\) and \(k\) as above, the degree \(D\) in Section \ref{sec:4} is \(W H^{O(1)}\). The binomial coefficient in Section \ref{sec:5} costs \(\exp(W H^{O(1)})\) even by counting ordered monomials. This proves Lemma \ref{thm:smooth} and completes Theorem \ref{thm:main}.\end{namedproof}

\section{Relative Gaussian probabilities on unbounded regions}\label{sec:10}

A halfspace can lie so far from the origin that printing its Gaussian probability in ordinary fixed-point notation costs more than our algorithm. We return its logarithm. The important step is to move the origin before approximating the Gaussian. The distance moved affects the number of bits in a coefficient but never the number of supporting planes.

We use \hyperref[sec:1]{the algorithm outlined above} via Theorem \ref{thm:main} on bounded level sets.

\begin{statementblock}{Corollary}{gaussian}{Gaussian probabilities and convex potentials}

Let \(P\) be a full-dimensional rational polyhedron in dimension \(d\ge1\) with \(m\) inequalities, possibly unbounded. Put

\[       V(x)=\tfrac12 x^\top Q x+\max_{1\le i\le s}(a_i^\top x+b_i)\]

with rational data, \(Q\) symmetric positive semidefinite and \(s\ge1\). Suppose \(V\) tends to infinity along every sequence in \(P\) escaping to infinity. For rational \(0<\varepsilon\le1/2\) one can compute \(\log\int_P e^{-V(x)}\,dx\) to additive error \(\varepsilon\) in deterministic bit time

\[      \operatorname{poly}(L)\exp O\big(\sqrt d\,
           \log^C(4(m+s)d/\varepsilon)\big).\]

Here \(L\) includes the potential and \(C\) is as in Theorem \ref{thm:main}, enlarged to at least one. This includes the log probability of \(P\) under any nonsingular Gaussian with rational mean and covariance.

\end{statementblock}

\begin{namedproof}{Corollary}{gaussian}{Proof}

Minimize the quadratic with one epigraph variable for the maximum. After clearing denominators the Hessian is a positive multiple of \(\operatorname{diag}(Q,0)\). The exact algorithm of \href{https://doi.org/10.1016/0041-5553(80)90098-1}{Kozlov, Tarasov and Khachiyan} gives a rational minimizer \(x_*\) in polynomial bit time. Write \(y=x-x_*\) and

\[     V(x)-V(x_*)=g(y)+\sum_{j=1}^r c_j l_j(y)^2 .\]

Here \(g\) is the maximum of the shifted affine terms including the linear term from the quadratic, and \(c_j>0\) and the linear forms \(l_j\) come from rational symmetric elimination with \(r\le d\). All bit lengths are polynomial by minor bounds. We have \(g(0)=0\) and \(g(y)\ge0\) for feasible \(y\). Otherwise moving a small fraction toward \(y\) would lower the objective since \(g(\lambda y)\le\lambda g(y)\) and the rest scales quadratically.

Lift the integral by introducing \(u_j\ge c_j l_j(y)^2\). Integrating \(\exp(-\sum u_j)\) over these half-lines gives exactly the quadratic factor. The new energy is \(E=g(y)+\sum u_j\). Write \(A(t)\) for the volume on the lifted domain with \(E\le t\), and \(D=d+r\). All positive levels have interior by moving from the minimum toward an interior point and taking small strict excesses. They are bounded by the hypothesis and \(0\le u_j\le t\). The shifted integral equals

\[               J=\int_0^\infty e^{-t}A(t)\,dt .\]

Scaling toward the origin gives \(A(t)\le t^D A(1)\) for \(t\ge1\), so \(J\) is finite. The tail above \(T\) costs at most \(2^D e^{-T/2}J\). A point of energy below \(T\) still contributes \(e^{-T}\) to this tail. Integrating first in \(t\) gives the exact integrand \(e^{-\max(E,T)}\) on the whole lift. Bound it by \(e^{-T/2}e^{-E/2}\). Halving all coordinates preserves feasibility and gives energy at most \(E/2\), so the integral of the second factor is at most \(2^D J\).

Choose an integer \(T=O(D+\log(1/\varepsilon))\) with \(2^D e^{-T/2}\le\varepsilon/64\). For each \(j\) choose dyadic \(s_j>0\) such that \(c_js_j^2\in[1,4]\). In the coordinate \(v=l_j(y)/s_j\) replace the quadratic by its maximum of tangent lines at mesh \(1/M\) on \([-T-1,T+1]\), including both endpoints and zero. Choose \(M\) minimally with \(4D/M^2\le\delta=\varepsilon/64\). The relaxed level \(E\le T\) still forces \(|v|\le T+1\) by the endpoint tangents. The error of each approximation there is at most \(4/M^2\). Adding \(4/M^2\) to each \(u_j\) translates a relaxed level into a true level. Thus the bounded rational polytopes obtained this way have volumes

\[               A(t)\le \widetilde A(t)\le A(t+\delta)
                         \quad(0<t\le T).\]

No projection-volume oracle is needed. The constraint on \(E\) uses just \(s\) ordinary inequalities. Each lifted coordinate costs polynomially many inequalities in \(d,1/\varepsilon\), independently of conditioning.

Partition \([0,T]\) into equal cells of length at most \(\delta\). Use the relaxed volume at the right endpoint with the exact integral of \(e^{-t}\) on the cell. The sum lies between \((1-\varepsilon/64)J\) and \(e^{2\delta}J\) by monotonicity and a change of variable. Evaluate each volume by Theorem \ref{thm:main} to relative error \(\delta\) and each positive weight to the same precision. The weights have polynomial bit length at that accuracy since \(T\) is polynomial and the number of cells may be chosen minimally. Rational inner and outer boxes from linear programming bound the positive volumes between powers of two with polynomial bit exponents. Take the logarithm of the sum to error \(\delta\) and subtract the exact \(V(x_*)\). This fits the tolerance. For the Gaussian, expand the translated quadratic and subtract \((d\log(2\pi)+\log\det\Sigma)/2\) for covariance \(\Sigma\), using half the tolerance for each calculation. All elementary evaluations use polynomial bit time by range reduction and convergent series. This proves the corollary.\end{namedproof}

\section*{AI methodology}
The author directed the research and contributed ideas that shaped
the proof strategy. OpenAI's ChatGPT and Codex developed the
mathematical arguments, drafted the paper and reviewed the proofs.
Independent human review and formal verification of the complete
argument remain open.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}